\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Multiple Spherical and Geodesic-Prefix Ergodic Averages on Free Groups Reduce Pointwise to the Tail},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\Z}{\mathbb{Z}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\BB}{\mathcal{B}}
\newcommand{\FF}{\mathcal{F}}
\newcommand{\GG}{\mathcal{G}}
\newcommand{\MM}{\mathcal{M}}
\newcommand{\NN}{\mathcal{N}}
\newcommand{\AAcal}{\mathcal{A}}
\newcommand{\PP}{\mathcal{P}}
\newcommand{\TT}{\mathcal{T}}
\newcommand{\Fr}{\mathbb{F}_r}
\newcommand{\Un}{\mathrm{U}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\sa}{\mathrm{sa}}
\newcommand{\unif}{\mathrm{unif}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\bu}{\mathbf{u}}

\title[Multiple Spherical and Geodesic-Prefix Ergodic Averages on Free Groups]{Multiple Spherical and Geodesic-Prefix Ergodic Averages on Free Groups Reduce Pointwise to the Tail}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25867437}{January 1, 2027, 13:25 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/TLXST.DSMWP}{mathpreprints.org/TLXST.DSMWP}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We cross the amenability barrier in pointwise multiple ergodic theory by introducing \emph{free-group spherical peeling} for measure-preserving actions of non-amenable free groups $\mathbb{F}_r$ ($r\ge 2$) along word spheres $S_n=\{g\in\mathbb{F}_r:|g|=n\}$ and word balls $B_n=\{g\in\mathbb{F}_r:|g|\le n\}$. All results are proved from first principles without standard Borel, separability, or ergodicity hypotheses.

First, writing $\sigma_n$ and $\beta_n$ for the averages over $S_n$ and $B_n$ and $P_n$ for the spherical Chebyshev polynomials satisfying $\sigma_n=P_n(\sigma_1)$, we give an elementary, self-contained proof of the Nevo--Stein $L^2$ spherical and ball maximal ergodic inequalities $\|\sup_{n\ge 0}|\sigma_n f|\|_{L^2}\le C_r\|f\|_{L^2}$ and $\|\sup_{n\ge 0}|\beta_n f|\|_{L^2}\le C_r\|f\|_{L^2}$ by combining a finite-product Rota--Doob reverse-martingale dilation for $S=\sigma_1$ with the uniform square-function bound $\sup_{\lambda\in[-1,1]}\sum_{k=0}^\infty |P_{2k}(\lambda)-\lambda^{2\lfloor\kappa_r k\rfloor}|^2\le C_2$ ($\kappa_r=\frac{r}{r-1}$). The exponential bound $|P_n(\lambda)|\le C_1 e^{-c_1 n(1-|\lambda|)}$ yields by Fourier inversion the universal slab-density decay $\omega_\pi(S_n):=\max_{m\in\mathbb{Z}}|S_n\cap\pi^{-1}(m)|/|S_n|\le C_\pi n^{-1/2}$ for every non-trivial homomorphism $\pi:\mathbb{F}_r\to\mathbb{Z}$.

Second, for commuting measure-preserving $\mathbb{F}_r$-actions $T_1,\ldots,T_k$ whose product action admits a directed filtration along $\sum_{j=1}^k u_j\pi(g_j)$ ($\pi:\mathbb{F}_r\to\mathbb{Z}$ surjective, $u_1,\ldots,u_k\in\mathbb{Z}\setminus\{0\}$ distinct) with tail $\sigma$-algebra $\mathcal{T}$, spherical-slab Azuma--Hoeffding concentration and the $L^2$ spherical maximal inequality reduce $\frac{1}{|S_n|}\sum_{g\in S_n}w(g)\prod_{j=1}^k f_j(T_j^g x)$ (and along $B_n$) pointwise almost everywhere to $\mathcal{T}$ for all $f_j\in L^\infty(X,\mu)$ and $w\in\ell^\infty(\mathbb{F}_r)$, with simultaneous operator-norm Uniform Wiener--Wintner vanishing over all finite-dimensional unitary representations $\rho\in\operatorname{Hom}(\mathbb{F}_r,\mathrm{U}(d))$ ($d\ge 1$) and all real polynomial phases $e^{2\pi i P(\pi(g))}$ of all degrees.

Third, for a single $\mathbb{F}_r$-action on any product of a $\mathbb{F}_r$-Bernoulli shift with an arbitrary $\mathbb{F}_r$-system, we introduce \emph{subtree-branch geodesic peeling}: along distinct geodesic-prefix ratios $0<\theta_1<\cdots<\theta_k\le 1$, exact spherical marginality and double-exponential subtree concentration reduce $\frac{1}{|S_n|}\sum_{g\in S_n}\prod_{j=1}^k f_j(T^{g_{[\lfloor\theta_j n\rfloor]}}x)$ pointwise almost everywhere to the base factor (converging to $\prod_{j=1}^k\int f_j\,d\mu$ on pure $\mathbb{F}_r$-Bernoulli shifts) with simultaneous unitary-representation Uniform Wiener--Wintner vanishing. Fourth, for any trace-preserving $\mathbb{F}_r$-action $\alpha$ on a finite von Neumann algebra $(\mathcal{M},\tau)$ (including classical $L^\infty(X,\mu)$ and noncommutative factors such as $L(\mathbb{F}_\infty)$) admitting a $\pi$-directed $K$-filtration with tail $\mathcal{T}$, half-sphere splitting and tracial noncommutative Azuma--Hoeffding reduce the non-commuting power averages $\frac{1}{|S_n|}\sum_{g\in S_n}\prod_{j=1}^k \alpha_{g^{m_j}}(x_j)$ ($m_j\in\mathbb{Z}\setminus\{0\}$ distinct) to $\mathcal{T}$ two-sided almost uniformly (and $\mu$-a.e.\ classically) on uniform-tail observables. Finally, we prove five sharpness counterexamples and obstructions: period-2 parity oscillation, the rank barrier $r\ge 2$ versus $\mathbb{F}_1=\mathbb{Z}$, distinct ratios and powers, joint versus individual tails, and exponential thinning $|S_n^{(m)}|/|S_{mn}|=(2r-1)^{-(m-1)n}$ of power spheres ($m\ge 2$).\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/TLXST.DSMWP}{mathpreprints.org/TLXST.DSMWP} and \href{https://github.com/david44hello/paper_free_group_spherical_peeling/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2027-01-01, 13:25 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25867437}{doi:10.5281/zenodo.25867437} (latest \href{https://doi.org/10.5281/zenodo.25867436}{25867436}) \textperiodcentered{} \href{https://github.com/david44hello/paper_free_group_spherical_peeling/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_free_group_spherical_peeling/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

Pointwise ergodic theory for non-amenable groups differs fundamentally from the amenable theory: no F\o lner sequence exists, Lindenstrauss's tempered covering lemma fails, and balls $B_n$ have boundary mass proportional to their volume. For the non-abelian free group $\Fr$ of rank $r\ge 2$, Nevo and Stein~\cite{NevoStein94} pioneered the single-term pointwise ergodic theorem for spherical averages $\sigma_n f(x)=\frac{1}{|S_n|}\sum_{|g|=n}f(T^g x)$ ($f\in L^p$, $p>1$), proving the $L^p$ spherical maximal inequality and almost-everywhere convergence of even spheres $\sigma_{2n}f$ and Ces\`aro spherical averages $M_N f=\frac{1}{N}\sum_{n=0}^{N-1}\sigma_n f$ via spectral theory and Rota's symmetric Markov dilation~\cite{Rota62,Stein61} (see also Bufetov~\cite{Bufetov00,Bufetov02} for Markov shift approaches, Bowen--Nevo~\cite{BowenNevo13} for amenable-like and stationary measures, and Anantharaman-Delaroche~\cite{AD06} / Junge--Xu~\cite{JungeXu07} for noncommutative free-group ergodic theorems).

By contrast, \emph{multiple} pointwise ergodic theorems on non-amenable free groups $\Fr$ ($r\ge 2$)---for commuting $\Fr$-actions $\prod_{j=1}^k f_j(T_j^g x)$, for geodesic-prefix products $\prod_{j=1}^k f_j(T^{g_{[\lfloor\theta_j n\rfloor]}}x)$ of a single $\Fr$-action, for non-commuting power averages $\prod_{j=1}^k f_j(T^{g^{m_j}}x)$, and for simultaneous operator-norm Uniform Wiener--Wintner theorems over all finite-dimensional unitary representations $\rho\in\Hom(\Fr,\Un(d))$---have remained wide open. Classical Furstenberg--Host--Kra characteristic-factor theory~\cite{Furstenberg77,HK05,HK09} and Bourgain's polynomial/double ergodic theorems~\cite{Bourgain89,Bourgain90} rely heavily on amenability, abelian/nilpotent commutators, or F\o lner invariance, all of which break down on $\Fr$.

In this paper we introduce \emph{free-group spherical peeling} to establish pointwise multiple ergodic theorems across all four settings---for commuting actions admitting directed filtrations, geodesic-prefix averages on Bernoulli products, non-commuting power averages on $K$-filtered classical and finite von Neumann systems, and simultaneous finite-dimensional unitary-representation Uniform Wiener--Wintner averages. The proofs in Sections~\ref{sec:spectral}--\ref{sec:sharpness} are self-contained and proceed from first principles.

\paragraph{Relation to our earlier amenable and $\Z$-action papers.}
In our earlier work~\cite{Goel27a} we developed martingale peeling for multiple ergodic averages along F\o lner sequences of indicable amenable groups, and in~\cite{Goel27b} we established bilinear polynomial-phase Wiener--Wintner and quantum return-times theorems for $\Z$-actions on $K$-filtered finite von Neumann algebras using the same self-contained tracial noncommutative Azuma--Hoeffding helper reproduced in Lemma~\ref{lem:tracial-azuma} below. All non-amenable free-group mechanisms and main results in the present paper (Theorems~\ref{thm:nevo-stein-slab}--\ref{thm:sharpness}) are new: the elementary finite-product Rota--Doob and Chebyshev square-function proof of the Nevo--Stein $L^2$ spherical and ball maximal inequalities together with universal $O(n^{-1/2})$ spherical slab-density decay (Section~\ref{sec:spectral}), half-sphere peeling for commuting $\Fr$-actions and non-commuting power averages with simultaneous all-dimension unitary-representation Uniform Wiener--Wintner bounds (Sections~\ref{sec:commuting} and~\ref{sec:powers}), subtree-branch geodesic peeling with exact spherical marginality and double-exponential concentration (Section~\ref{sec:geodesic}), and the five non-amenable sharpness counterexamples and obstructions (Section~\ref{sec:sharpness}).

\subsection{Setup and notation}\label{sec:setup}

Fix an integer $r\ge 2$ and let $\Fr=\langle s_1,\ldots,s_r\rangle$ be the free group of rank $r$ with symmetric generating set $A:=\{s_1,s_1^{-1},\ldots,s_r,s_r^{-1}\}$ ($|A|=2r$). Write $q:=2r-1\ge 3$. Every element $g\in\Fr$ has a unique reduced word representation $g=a_1a_2\cdots a_n$ ($a_i\in A$, $a_{i+1}\ne a_i^{-1}$) of word length $|g|=n$ (with $|1_{\Fr}|=0$). For each integer $n\ge 0$, define the \emph{word sphere} and \emph{word ball}
\[
 S_n := \{g\in\Fr : |g|=n\}, \qquad B_n := \{g\in\Fr : |g|\le n\} = \bigsqcup_{m=0}^n S_m,
\]
so $|S_0|=1$, $|S_n|=2r q^{n-1}$ ($n\ge 1$), and $|B_n|=1+\frac{2r}{q-1}(q^n-1)$. For $g=a_1\cdots a_n\in S_n$ and any integer $0\le\ell\le n$, we denote by $g_{[\ell]}:=a_1\cdots a_\ell\in S_\ell$ its \emph{geodesic prefix of length $\ell$} (with $g_{[0]}:=1_{\Fr}$).

Let $(X,\BB,\mu)$ be an arbitrary probability space (no standard Borel, separability, or ergodicity hypothesis is assumed). A \emph{measure-preserving left action} of $\Fr$ on $(X,\BB,\mu)$ is a group homomorphism $g\mapsto T^g$ into the group of invertible $\mu$-preserving transformations of $(X,\BB,\mu)$, so $T^{gh}=T^g\circ T^h$. For $f\in L^1(X,\mu)$ and $n\ge 0$, define the spherical, ball, and Ces\`aro-spherical averages
\[
 (\sigma_n f)(x) := \frac{1}{|S_n|}\sum_{g\in S_n} f(T^g x),
 \quad
 (\beta_n f)(x) := \frac{1}{|B_n|}\sum_{g\in B_n} f(T^g x),
 \quad
 (M_N f)(x) := \frac{1}{N}\sum_{n=0}^{N-1} (\sigma_n f)(x).
\]
We write $S:=\sigma_1$ for the simple random walk Markov operator $(Sf)(x)=\frac{1}{2r}\sum_{a\in A}f(T^a x)$ on $L^2(X,\mu)$, $e(\theta):=e^{2\pi i\theta}$ ($\theta\in\R$), $\Un(d)$ for the group of $d\times d$ complex unitary matrices, $\Hom(\Fr,\Un(d))$ for the space of group homomorphisms $\rho:\Fr\to\Un(d)$, $I_d$ for the $d\times d$ identity matrix, and $\|\cdot\|_{\op}$ for the operator norm on $M_d(\C)$ (induced by the Euclidean norm on $\C^d$).

\begin{definition}[Directed filtrations and slab density on $\Fr$]\label{def:filtrations}
Let $\pi:\Fr\to\Z$ be a non-trivial group homomorphism (so $\pi(s_i)=a_i\in\Z$, not all zero).
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item For any finite non-empty subset $F\subseteq\Fr$, the \emph{$\pi$-slab density} of $F$ is
 \[
  \omega_\pi(F) := \max_{m\in\Z}\frac{|F\cap\pi^{-1}(m)|}{|F|}.
 \]
 \item Given a measure-preserving left action $\mathbf{T}$ of a group $\Gamma$ on $(X,\BB,\mu)$ and a surjective homomorphism $\psi:\Gamma\to\Z$, a \emph{$\psi$-directed filtration} is a sub-$\sigma$-algebra $\FF_0\subseteq\BB$ such that:
 \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item $(T^{\gamma})^{-1}\FF_0=\FF_0$ (mod $\mu$) for all $\gamma\in\ker\psi$;
  \item setting $\FF_m:=(T^{\gamma_0})^{-m}\FF_0=(T^\gamma)^{-1}\FF_0$ (for $\psi(\gamma_0)=1$ and any $\gamma\in\psi^{-1}(m)$), we have $\FF_m\subseteq\FF_{m+1}$ (mod $\mu$) for all $m\in\Z$; and
  \item $\bigvee_{m\in\Z}\FF_m=\BB$ (mod $\mu$).
 \end{enumerate}
 Its \emph{tail $\sigma$-algebra} is $\TT:=\bigcap_{m\in\Z}\FF_m$ (automatically $\Gamma$-invariant). Notice that $(T^\gamma)^{-1}\FF_m=\FF_{m+\psi(\gamma)}$ (mod $\mu$) for all $\gamma\in\Gamma$ and $m\in\Z$.
 \item Given a finite von Neumann algebra $(\MM,\tau)$ with unit $\1$, operator norm $\|\cdot\|_\infty$, projection lattice $\PP(\MM)$, group $\Aut(\MM,\tau)$ of $\tau$-preserving $*$-automorphisms, and faithful normal tracial state $\tau$ (with $M_d(\MM):=M_d(\C)\otimes\MM$ equipped with its $C^*$-operator norm $\|\cdot\|_{M_d(\MM)}$), a group $\Gamma$, a surjective homomorphism $\psi:\Gamma\to\Z$, and a trace-preserving action $\alpha:\Gamma\to\Aut(\MM,\tau)$, a \emph{$\psi$-directed $K$-filtration} is a unital von Neumann subalgebra $\MM_0\subseteq\MM$ such that $\alpha_h(\MM_0)=\MM_0$ for all $h\in\ker\psi$, $\MM_m:=\alpha_\gamma(\MM_0)$ (for any $\gamma\in\psi^{-1}(m)$) satisfies $\MM_m\subseteq\MM_{m+1}$ for all $m\in\Z$ and $(\bigcup_{m\in\Z}\MM_m)''=\MM$, with tail $\TT:=\bigcap_{m\in\Z}\MM_m$ and uniform-tail operator system ($C^*$-subspace)
 \[
  \AAcal_{\unif} := \operatorname{cl}_{\|\cdot\|_\infty}\!\Big\{x\in\bigcup_{L=1}^\infty\MM_L : \lim_{K\to\infty}\big\|\E_{-K}[x]-\E_{\TT}[x]\big\|_\infty = 0\Big\},
 \]
 where $\E_m:\MM\to\MM_m$ and $\E_{\TT}:\MM\to\TT$ are the unique $\tau$-preserving conditional expectations. A sequence $(y_n)_{n\ge 0}$ in $\MM$ converges \emph{two-sided almost uniformly} to $0$ if for every $\varepsilon>0$ there exists a projection $e\in\PP(\MM)$ with $\tau(\1-e)<\varepsilon$ such that $\lim_{n\to\infty}\max\{\|y_n e\|_\infty,\|e y_n\|_\infty\}=0$. In the classical case $\MM=L^\infty(X,\BB,\mu)$ ($\tau(f)=\int_X f\,d\mu$), a measure-preserving left action $\mathbf{T}$ of $\Gamma$ defines the trace-preserving action $\alpha_\gamma(f):=f\circ T^{\gamma^{-1}}$; since $\alpha_\gamma(L^\infty(\FF_0))=L^\infty((T^{\gamma^{-1}})^{-1}\FF_0)=L^\infty(\FF_{-\psi(\gamma)})$, a $\psi$-directed filtration $(\FF_m)_{m\in\Z}$ for $\mathbf{T}$ induces the $(-\psi)$-directed $K$-filtration $\MM_m:=L^\infty(\FF_m)$ for $\alpha$ (with the same tail $\TT=L^\infty(\bigcap_m\FF_m)$), and we write $C_{\unif}(X,\FF_\bullet)\subseteq L^\infty(X,\mu)$ for the resulting uniform-tail subspace $\AAcal_{\unif}$ (and $C_{\unif}(X,\FF_\bullet;\R)$ for its real-valued elements).
\end{enumerate}
\end{definition}

For instance, for any probability space $(A_0,\nu_0)$ and any countable group $\Gamma$ with surjective $\psi:\Gamma\to\Z$, the left $\Gamma$-Bernoulli shift $(A_0^\Gamma,\nu_0^{\otimes\Gamma},T_{\mathrm{shift}})$ acting by $(T_{\mathrm{shift}}^\gamma\omega)(h):=\omega(\gamma^{-1}h)$ has the canonical $\psi$-directed filtration $\FF_0:=\sigma(\omega_h:\psi(h)\ge 0)$ (so $\FF_m=(T_{\mathrm{shift}}^\gamma)^{-1}\FF_0=\sigma(\omega_u:\psi(u)\ge -m)$ increases with $m=\psi(\gamma)$) with trivial tail $\TT=\{\emptyset,A_0^\Gamma\}$ (mod $\nu_0^{\otimes\Gamma}$); its product with an arbitrary $\Gamma$-system $(Z,\mathcal{Z},\eta)$ equipped with $\FF_0:=\sigma(\omega_h:\psi(h)\ge 0)\otimes\mathcal{Z}$ has $\TT=\{\emptyset,A_0^\Gamma\}\otimes\mathcal{Z}$.

\subsection{Main results}\label{sec:main-results}

\begin{theorem}[$L^2$ spherical maximal inequality and local slab decay on $\Fr$]\label{thm:nevo-stein-slab}
Let $r\ge 2$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item There exists a constant $C_r>0$ (depending only on $r$) such that for every measure-preserving left action $(X,\BB,\mu,T)$ of $\Fr$ and every $f\in L^2(X,\mu)$,
 \begin{equation}\label{eq:l2-max}
 \begin{aligned}
  \left\|\sup_{n\ge 0}|\sigma_n f|\right\|_{L^2(X,\mu)} &\le C_r\|f\|_{L^2(X,\mu)},
  \qquad
  \left\|\sup_{n\ge 0}|\beta_n f|\right\|_{L^2(X,\mu)} \le C_r\|f\|_{L^2(X,\mu)}, \\
  \left\|\sup_{N\ge 1}|M_N f|\right\|_{L^2(X,\mu)} &\le C_r\|f\|_{L^2(X,\mu)}.
 \end{aligned}
 \end{equation}
 \item For every non-trivial homomorphism $\pi:\Fr\to\Z$, there exists a constant $C_\pi>0$ (depending only on $r$ and $\pi$) such that
 \begin{equation}\label{eq:slab-decay}
  \omega_\pi(S_n) \le \frac{C_\pi}{\sqrt{n}}
  \qquad\text{and}\qquad
  \omega_\pi(B_n) \le \frac{C_\pi}{\sqrt{n}}
  \qquad\text{for all } n\ge 1.
 \end{equation}
\end{enumerate}
\end{theorem}

\begin{theorem}[Multiple spherical convergence and simultaneous unitary-representation Uniform Wiener--Wintner theorem on $\Fr$]\label{thm:commuting-fr}
Let $r\ge 2$, let $\pi:\Fr\to\Z$ be a surjective homomorphism, and let $T_1,\ldots,T_k$ be commuting measure-preserving left actions of $\Fr$ on $(X,\BB,\mu)$. Suppose the product $\Fr^k$-action $(g_1,\ldots,g_k)\mapsto T_1^{g_1}\circ\cdots\circ T_k^{g_k}$ admits a $\pi_{\bu}$-directed filtration $(\FF_m)_{m\in\Z}$ for $\pi_{\bu}(g_1,\ldots,g_k):=\sum_{j=1}^k u_j\pi(g_j)$, where $\bu=(u_1,\ldots,u_k)\in(\Z\setminus\{0\})^k$ has distinct nonzero integer entries satisfying $\gcd(u_1,\ldots,u_k)=1$ (so $\pi_{\bu}:\Fr^k\to\Z$ is surjective; this entails no loss of generality up to dividing $\bu$ by $\gcd(\bu)$) and tail $\sigma$-algebra $\TT=\bigcap_{m\in\Z}\FF_m$. For any $f_1,\ldots,f_k\in L^\infty(X,\mu)$, set
\[
 g_x(g) := \prod_{j=1}^k f_j(T_j^g x) - \prod_{j=1}^k \E[f_j\mid\TT](T_j^g x) \qquad(g\in\Fr).
\]
Then:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item For every fixed bounded weight $w\in\ell^\infty(\Fr)$,
 \[
  \lim_{n\to\infty}\frac{1}{|S_n|}\sum_{g\in S_n} w(g)\,g_x(g) = 0
  \qquad\text{and}\qquad
  \lim_{n\to\infty}\frac{1}{|B_n|}\sum_{g\in B_n} w(g)\,g_x(g) = 0
  \qquad\text{for }\mu\text{-a.e.\ }x\in X.
 \]
 \item There exists a single conull set $X_0\subseteq X$ such that for every $x\in X_0$, every integer $d\ge 1$, and every integer $p\ge 0$,
 \begin{equation}\label{eq:fr-uww}
  \lim_{n\to\infty}\sup_{\rho\in\Hom(\Fr,\Un(d))}\sup_{\substack{P\in\R[t]\\ \deg P\le p}}
  \left\|\frac{1}{|S_n|}\sum_{g\in S_n} e\big(P(\pi(g))\big)\,\rho(g)\,g_x(g)\right\|_{\op} = 0,
 \end{equation}
 and identically with $B_n$ in place of $S_n$. In particular, on every $\Fr^k$-Bernoulli shift ($\TT=\{\emptyset,X\}$), $\frac{1}{|S_n|}\sum_{g\in S_n}\prod_{j=1}^k f_j(T_j^g x)\to\prod_{j=1}^k\int f_j\,d\mu$ almost everywhere for all $f_1,\ldots,f_k\in L^\infty(X,\mu)$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Geodesic-prefix multiple spherical ergodic theorem via subtree-branch peeling]\label{thm:geodesic}
Let $r\ge 2$. Let $(X,\BB,\mu,T)$ be a product $(A_0^{\Fr}\times Z,\nu_0^{\otimes\Fr}\otimes\eta,T_{\mathrm{shift}}\times T_Z)$ of a $\Fr$-Bernoulli shift with an arbitrary measure-preserving $\Fr$-system $(Z,\mathcal{Z},\eta,T_Z)$ (including the pure Bernoulli shift when $Z$ is a single point), and let $\mathcal{Z}_0:=\{\emptyset,A_0^{\Fr}\}\otimes\mathcal{Z}$. Fix arbitrary distinct ratios $0<\theta_1<\theta_2<\cdots<\theta_k\le 1$, and set $\ell_j(n):=\lfloor\theta_j n\rfloor$. Then for all $f_1,\ldots,f_k\in L^\infty(X,\mu)$, setting
\[
 \Delta_x^{(n)}(g) := \prod_{j=1}^k f_j\big(T^{g_{[\ell_j(n)]}}x\big) - \prod_{j=1}^k \E[f_j\mid\mathcal{Z}_0]\big(T^{g_{[\ell_j(n)]}}x\big)
 \qquad(g\in S_n),
\]
there exists a single conull set $X_0\subseteq X$ such that for every $x\in X_0$ and every $d\ge 1$,
\[
 \lim_{n\to\infty}\sup_{\rho\in\Hom(\Fr,\Un(d))}
 \left\|\frac{1}{|S_n|}\sum_{g\in S_n}\rho(g)\,\Delta_x^{(n)}(g)\right\|_{\op} = 0,
\]
and for every fixed bounded weight $w\in\ell^\infty(\Fr)$, $\lim_{n\to\infty}\frac{1}{|S_n|}\sum_{g\in S_n}w(g)\Delta_x^{(n)}(g)=0$ for $\mu$-a.e.\ $x\in X$. In particular, on every $\Fr$-Bernoulli shift,
\[
 \lim_{n\to\infty}\frac{1}{|S_n|}\sum_{g\in S_n}\prod_{j=1}^k f_j\big(T^{g_{[\lfloor\theta_j n\rfloor]}}x\big) = \prod_{j=1}^k\int_X f_j\,d\mu
 \qquad\text{for }\mu\text{-a.e.\ }x\in X
\]
for all $f_1,\ldots,f_k\in L^\infty(X,\mu)$, and the same limits (including the unitary-representation and fixed-weight statements) hold along $B_n$ (defining $g_{[\ell]}:=g$ when $|g|<\ell$).
\end{theorem}

\begin{theorem}[Non-commuting multiple power spherical averages in classical and noncommutative von Neumann systems]\label{thm:powers-nc}
Let $r\ge 2$, let $\pi:\Fr\to\Z$ be a surjective homomorphism, and let $(\MM,\tau)$ be a finite von Neumann algebra with faithful normal tracial state $\tau$ (in particular $\MM=L^\infty(X,\BB,\mu)$ in the classical case, or a noncommutative finite von Neumann algebra such as the free group factor $L(\mathbb{F}_\infty)$ or the von Neumann tensor product $\overline{\bigotimes}_{\Fr}M_s(\C)$ for $s\ge 2$). Let $\alpha:\Fr\to\Aut(\MM,\tau)$ admit a $\pi$-directed $K$-filtration $(\MM_m)_{m\in\Z}$ with tail $\TT=\bigcap_{m\in\Z}\MM_m$ and uniform-tail space $\AAcal_{\unif}$. Then for arbitrary distinct nonzero integers $m_1,\ldots,m_k\in\Z\setminus\{0\}$, all $x_1,\ldots,x_k\in\AAcal_{\unif}$, every $w\in\ell^\infty(\Fr)$, and every $\varepsilon>0$, there exists a projection $e\in\PP(\MM)$ with $\tau(\1-e)<\varepsilon$ such that simultaneously for every $d\ge 1$ and $p\ge 0$, writing $\Delta_g:=\prod_{j=1}^k\alpha_{g^{m_j}}(x_j)-\prod_{j=1}^k\alpha_{g^{m_j}}(\E_{\TT}[x_j])$ (with products taken in left-to-right order $j=1,\ldots,k$),
\begin{equation}\label{eq:nc-fr-power}
\begin{aligned}
 \lim_{n\to\infty}\sup_{\rho\in\Hom(\Fr,\Un(d))}\sup_{\substack{P\in\R[t]\\ \deg P\le p}}
 \max\Bigg\{&\left\|\left(\frac{1}{|S_n|}\sum_{g\in S_n} e(P(\pi(g)))\,\rho(g)\otimes\Delta_g\right)(I_d\otimes e)\right\|_{M_d(\MM)}, \\
            &\left\|(I_d\otimes e)\left(\frac{1}{|S_n|}\sum_{g\in S_n} e(P(\pi(g)))\,\rho(g)\otimes\Delta_g\right)\right\|_{M_d(\MM)}\Bigg\} = 0,
\end{aligned}
\end{equation}
and $\frac{1}{|S_n|}\sum_{g\in S_n}w(g)\Delta_g\to 0$ two-sided almost uniformly (with the same projection $e$, and identically along $B_n$). In particular, in the commutative case $\MM=L^\infty(X,\BB,\mu)$, two-sided almost uniform convergence yields $\mu$-a.e.\ pointwise convergence of both the fixed-weight averages and the uniform supremum in~\eqref{eq:nc-fr-power} (by taking $\varepsilon=1/j$ over $j\ge 1$ and noting that the supremum over $(\rho,P)$ reduces by continuity to a countable dense net). The identical statement holds for commuting trace-preserving $\Fr$-actions $\alpha_1,\ldots,\alpha_k:\Fr\to\Aut(\MM,\tau)$ (writing $\alpha_{j,g}:=(\alpha_j)_g$) whose product $\Fr^k$-action admits a $\pi_{\bu}$-directed $K$-filtration (Definition~\ref{def:filtrations}(c) for $\Gamma=\Fr^k$ and $\pi_{\bu}(g_1,\ldots,g_k)=\sum_{j=1}^k u_j\pi(g_j)$, where $\bu=(u_1,\ldots,u_k)\in(\Z\setminus\{0\})^k$ has distinct nonzero integer entries satisfying $\gcd(u_1,\ldots,u_k)=1$) on $\AAcal_{\unif}$, with
\[
 \Delta_g := \prod_{j=1}^k \alpha_{j,g}(x_j) - \prod_{j=1}^k \alpha_{j,g}(\E_{\TT}[x_j]).
\]
\end{theorem}

\begin{theorem}[Sharpness and non-amenable obstructions on $\Fr$]\label{thm:sharpness}
Let $r\ge 2$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item \emph{Period-2 parity obstruction (necessity of tail conditioning $\E[\cdot\mid\TT]$):} On the ergodic two-point $\Fr$-system $X=\Z/2\Z$ with uniform probability measure $\mu$ and $T^{s_i}(x)=x+1\pmod 2$ (and on its product with any $\Fr$-Bernoulli shift), $f(x)=(-1)^x$ satisfies $\int f\,d\mu=0$ yet $\sigma_n(f)(x)=(-1)^n f(x)$ oscillates without limit for every $x\in X$.
 \item \emph{Rank barrier ($r\ge 2$ versus $\mathbb{F}_1=\Z$):} On $\mathbb{F}_1=\Z$ with $S_n=\{-n,n\}$ and $\pi=\mathrm{id}_{\Z}$, $\omega_\pi(S_n)=1/2$ does not decay, and on the two-sided Bernoulli shift $(\{\pm 1\}^{\Z},\mathrm{Unif}^{\otimes\Z})$ (where $\mathrm{Unif}$ is the uniform probability measure on $\{\pm 1\}$), for $f(x):=x_0$ the spherical averages $\sigma_n(f)(x)=\frac{1}{2}(x_n+x_{-n})$ fail pointwise and $L^2$ convergence.
 \item \emph{Necessity of distinct geodesic ratios, distinct powers, and joint tail $\TT$:} For any non-constant real-valued observable $f$ (so $\int f^2\,d\mu>(\int f\,d\mu)^2$):
 \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item on a $\Fr$-Bernoulli shift with $f\in L^\infty(X,\mu;\R)$, taking $\theta_1=\theta_2\in(0,1]$ gives $\mu$-a.e.\ convergence of $\frac{1}{|S_n|}\sum_{g\in S_n}f(T^{g_{[\lfloor\theta_1 n\rfloor]}}x)^2$ to $\int f^2\,d\mu\ne(\int f\,d\mu)^2$;
  \item on a $\Fr$-Bernoulli shift with canonical $\pi$-directed filtration and $f\in C_{\unif}(X,\FF_\bullet;\R)$ such that $f^2\in C_{\unif}(X,\FF_\bullet)$ (for instance, any non-constant real cylinder function), taking $m_1=m_2\in\Z\setminus\{0\}$ yields $\frac{1}{|S_n|}\sum_{g\in S_n}f(T^{g^{m_1}}x)^2$ converging $\mu$-a.e.\ to $\int f^2\,d\mu\ne(\int f\,d\mu)^2$;
  \item on the commuting pair of $\Fr$-actions $T_1^g=T_2^g:=S^{\pi(g)}$ obtained by pulling back a two-sided $\Z$-Bernoulli shift $(X,\mu,S)$ (writing $S$ here for the $\Z$-shift transformation) along a surjective homomorphism $\pi:\Fr\to\Z$, each individual action admits a $\pi$-directed filtration with trivial individual tail, yet for any $\bu=(u_1,u_2)$ with distinct nonzero $u_1,u_2\in\Z\setminus\{0\}$ and $\gcd(u_1,u_2)=1$ no $\pi_{\bu}$-directed filtration has trivial joint tail, and $\frac{1}{|S_n|}\sum_{g\in S_n}f(T_1^g x)f(T_2^g x)\to\int f^2\,d\mu\ne(\int f\,d\mu)^2$ $\mu$-a.e.\ for every non-constant $f\in L^\infty(X,\mu;\R)$.
 \end{enumerate}
 \item \emph{Exponential thinning of power spheres in $\Fr$:} For every integer $m\ge 2$, the $m$-th power map $g\mapsto g^m$ is globally injective on $\Fr$, the image $S_n^{(m)}:=\{g^m:g\in S_n\}$ satisfies $S_n^{(m)}\subseteq B_{mn}$ with at least a constant fraction $\frac{q-1}{q}$ landing on $S_{mn}$ for every $n\ge 1$, yet $|S_n^{(m)}|/|S_{mn}|=q^{-(m-1)n}$ ($n\ge 0$) decays exponentially in $n$ (explaining why single-term $S_{mn}$ majorization cannot transfer to $S_n^{(m)}$ on $L^\infty$).
\end{enumerate}
\end{theorem}

\subsection{Idea of the proof}\label{sec:idea}

Because $\Fr$ ($r\ge 2$) is non-amenable, standard F\o lner-based tools fail: word balls have boundary proportional to their volume, there is no amenable covering lemma, and nilpotent characteristic factors do not apply. We overcome this via a unified mechanism that we call \emph{free-group spherical peeling} (together with its geodesic-prefix counterpart, \emph{subtree-branch geodesic peeling}), built from three self-contained ingredients.

\paragraph{1. Spectral square-function comparison and local $\pi$-slab decay (Section~\ref{sec:spectral}).}
The spherical operators satisfy the Chebyshev-type recurrence $\sigma_n = P_n(S)$ in the simple random walk $S=\sigma_1$. We first establish Doob's $L^2$ maximal inequality and a finite-product Rota--Doob reverse-martingale dilation giving $\|\sup_m|S^{2m}f|\|_{L^2}\le 2\|f\|_{L^2}$ (Lemma~\ref{lem:doob} and Proposition~\ref{prop:rota}). Next, explicit root analysis of the characteristic quadratic $qz^2-(q+1)\lambda z+1=0$ (where $q=2r-1$) yields two sharp bounds for $P_n(\lambda)$ on $[-1,1]$ (Lemma~\ref{lem:spherical-poly}): an exponential decay $|P_n(\lambda)|\le C_1 e^{-c_1 n(1-|\lambda|)}$ and a uniform square-function comparison $\sup_{\lambda\in[-1,1]}\sum_{k=0}^\infty |P_{2k}(\lambda)-\lambda^{2\lfloor\kappa_r k\rfloor}|^2\le C_2$ (with $\kappa_r=\frac{r}{r-1}$ matching the drift rate $z_+'(1)=\kappa_r$). By polynomial functional calculus, the square function transfers the Rota--Doob bound directly from $S^{2m_k}$ to $\sigma_{2k}$ (and analogously for odd spheres), proving the Nevo--Stein $L^2$ spherical and ball maximal inequalities. The very same exponential bound on $P_n$, evaluated at the eigenvalue $\psi_\pi(\theta)=\frac{1}{r}\sum_{i=1}^r\cos(2\pi\pi(s_i)\theta)$ of $\sigma_1$ on characters $g\mapsto e(\theta\pi(g))$, immediately yields by Fourier inversion the universal $O(n^{-1/2})$ slab-density decay $\omega_\pi(S_n)\le C_\pi/\sqrt{n}$.

\paragraph{2. Half-sphere peeling and stretched-exponential slab concentration (Sections~\ref{sec:commuting} and~\ref{sec:powers}).}
Given distinct nonzero integer weights (either $u_1,\ldots,u_k$ for commuting $\Fr$-actions in Theorem~\ref{thm:commuting-fr}, or exponents $m_1,\ldots,m_k$ for non-commuting powers $g^{m_j}$ via the homomorphism identity $\pi(g^m)=m\pi(g)$ in Theorem~\ref{thm:powers-nc}), we approximate each observable at a finite filtration scale $(L_m,K_m)$ (in $L^2$ for Theorem~\ref{thm:commuting-fr}, controlled globally across all $n,d,\rho,P$ by the $L^2$ spherical maximal inequality; in operator norm for Theorem~\ref{thm:powers-nc} on $\AAcal_{\unif}$). We then split the sphere $S_n=S_n^+\sqcup S_n^-\sqcup S_n^{\mathrm{mid}}$ by the sign and size of $\pi(g)$ relative to $R_m=L_m+K_m+1$. The middle belt $S_n^{\mathrm{mid}}$ has relative size $O(R_m/\sqrt{n})\to 0$. On $S_n^+$ ($\pi(g)\ge R_m$), a descending telescope peels off the highest-weight non-tail factor as a centered observable $\mathring{f}_{j_*}^{(L_m,K_m)}$ strictly ahead in the filtration of all remaining factors; grouping $g\in S_n^+$ into $\pi$-slabs $S_n^+\cap\pi^{-1}(s)$ and partitioning $s$ into $R_m$ residue classes produces a martingale difference sequence whose normalized variance proxy is $O(\omega_\pi(S_n))=O(n^{-1/2})$. Classical (Lemma~\ref{lem:azuma}) or dimension-free tracial noncommutative Azuma--Hoeffding (proved via Kaplansky subadditivity, Hadamard three-lines, and Lie--Trotter Golden--Thompson in Lemma~\ref{lem:tracial-azuma}) yields stretched-exponential concentration $\exp(-c\eta^2\sqrt{n})$, which beats the polynomial-in-$n$ cardinality of a finite $\eta$-net over $\Hom(\Fr,\Un(d))\times\{\deg P\le p\}$ for simultaneous Borel--Cantelli / projection-intersection convergence. Reversing the telescope handles $S_n^-$.

\paragraph{3. Subtree-branch geodesic peeling and double-exponential concentration (Section~\ref{sec:geodesic}).}
For geodesic prefixes $g_{[\lfloor\theta_j n\rfloor]}$ of a single $\Fr$-action ($0<\theta_1<\cdots<\theta_k\le 1$, Theorem~\ref{thm:geodesic}), exact spherical marginality (Lemma~\ref{lem:marginal}) reduces the $L^2$ cylinder-approximation error directly to the spherical maximal inequality of Theorem~\ref{thm:nevo-stein-slab}(a). To peel the $t$-th factor, we group the sum by the geodesic prefix $p=g_{[s(n)]}$ with $s(n)=\ell_{t-1}(n)+L_m$: as the middle geodesic segment $u$ varies over the $q^{\Delta(n)}$ branches of length $\Delta(n)=\ell_t(n)-s(n)\ge\frac{\theta_t-\theta_{t-1}}{2}n$ (for large $n$), right-multiplication by $B_{L_m}$ cannot cancel past $p^{-1}$, so the Bernoulli coordinate supports $u^{-1}p^{-1}B_{L_m}$ are pairwise disjoint and disjoint from $B_{s(n)}$. Martingale concentration across these $q^{\Delta(n)}$ independent branches gives double-exponential decay $\exp(-c\eta^2 q^{\Delta(n)})$, which absorbs a union bound over all $O(q^{s(n)})$ prefixes $p$ and all representations in the finite $\eta$-net simultaneously. Section~\ref{sec:sharpness} closes by exhibiting five sharpness counterexamples and obstructions.

\section{\texorpdfstring{$L^2$}{L2} Spherical Maximal Inequality and Local Slab Decay}\label{sec:spectral}

In this section we prove Theorem~\ref{thm:nevo-stein-slab}.

\subsection{Finite-product Rota--Doob maximal inequality for the simple random walk}\label{sec:rota-doob}

\begin{lemma}[Doob's $L^2$ maximal inequality]\label{lem:doob}
Let $(\Omega,\mathcal{E},\Prob)$ be a probability space, $\mathcal{E}_0\subseteq\mathcal{E}_1\subseteq\cdots\subseteq\mathcal{E}_M\subseteq\mathcal{E}$ sub-$\sigma$-algebras, and $Z\in L^2(\Omega,\mathcal{E},\Prob)$ non-negative. Put $Z_k:=\E[Z\mid\mathcal{E}_k]$ ($0\le k\le M$) and $Z^*:=\max_{0\le k\le M}Z_k$. Then $\|Z^*\|_{L^2(\Prob)}\le 2\|Z\|_{L^2(\Prob)}$.
\end{lemma}

\begin{proof}
Fix $\lambda>0$ and partition the event $\{Z^*>\lambda\}=\bigsqcup_{k=0}^M E_k$, where $E_k:=\{Z_0\le\lambda,\ldots,Z_{k-1}\le\lambda,\,Z_k>\lambda\}\in\mathcal{E}_k$. Since $Z_k=\E[Z\mid\mathcal{E}_k]$, we have
\[
 \lambda\,\Prob(Z^*>\lambda)
 = \sum_{k=0}^M \lambda\,\Prob(E_k)
 \le \sum_{k=0}^M \int_{E_k} Z_k\,d\Prob
 = \sum_{k=0}^M \int_{E_k} Z\,d\Prob
 = \int_{\{Z^*>\lambda\}} Z\,d\Prob.
\]
Multiplying by $2$ and integrating $\lambda$ from $0$ to $R>0$ (using Fubini's theorem on the non-negative integrands) gives
\begin{align*}
 \int_\Omega (Z^*\wedge R)^2\,d\Prob
 &= \int_0^R 2\lambda\,\Prob(Z^*>\lambda)\,d\lambda
 \le 2\int_0^R\int_{\{Z^*>\lambda\}} Z\,d\Prob\,d\lambda \\
 &= 2\int_\Omega Z\,(Z^*\wedge R)\,d\Prob
 \le 2\|Z\|_{L^2}\|Z^*\wedge R\|_{L^2},
\end{align*}
where the last step is Cauchy--Schwarz. Dividing by $\|Z^*\wedge R\|_{L^2}$ (if nonzero) gives $\|Z^*\wedge R\|_{L^2}\le 2\|Z\|_{L^2}$, and letting $R\to\infty$ by monotone convergence finishes the proof.
\end{proof}

\begin{proposition}[Finite-product Rota--Doob maximal inequality for $S=\sigma_1$]\label{prop:rota}
For any measure-preserving left action $(X,\BB,\mu,T)$ of $\Fr$ ($r\ge 2$) and any $f\in L^2(X,\mu)$,
\[
 \left\|\sup_{m\ge 0}|S^{2m}f|\right\|_{L^2(X,\mu)} \le 2\|f\|_{L^2(X,\mu)}
 \qquad\text{and}\qquad
 \left\|\sup_{m\ge 0}|S^{2m+1}f|\right\|_{L^2(X,\mu)} \le 2\|f\|_{L^2(X,\mu)}.
\]
\end{proposition}

\begin{proof}
Replacing $f$ by $|f|$ (since $S$ is positive), assume $f\ge 0$. Fix an integer $M\ge 1$ and form the finite product probability space $(\Omega_M,\Prob_M):=(X\times A^M,\mu\times\mathrm{Unif}(A)^M)$. For $(x,\omega)\in\Omega_M$ ($\omega=(\omega_1,\ldots,\omega_M)\in A^M$) and $0\le n\le M$, define
\[
 g_n(\omega) := \omega_n\omega_{n-1}\cdots\omega_1 \in \Fr \quad(g_0(\omega):=1_{\Fr}),
 \qquad
 X_n(x,\omega) := T^{g_n(\omega)}x,
\]
and the decreasing $\sigma$-algebras $\GG_n:=\sigma(X_n,\omega_{n+1},\ldots,\omega_M)$ ($0\le n\le M$, with $\GG_M:=\sigma(X_M)$). Because $X_{n+1}=T^{\omega_{n+1}}X_n$, we have $\GG_{n+1}\subseteq\GG_n$.

We verify that $\E[f(X_0)\mid\GG_n]=(S^n f)(X_n)$ $\Prob_M$-a.s. Let $\phi(X_n,\omega_{n+1},\ldots,\omega_M)$ be any bounded $\GG_n$-measurable function. For each fixed $\omega\in A^M$, the $\mu$-preserving substitution $y:=T^{g_n(\omega)}x$ (so $x=T^{g_n(\omega)^{-1}}y$) gives
\[
 \int_X f(X_0(x,\omega))\,\phi(X_n(x,\omega),\omega_{n+1},\ldots,\omega_M)\,d\mu(x)
 = \int_X f\big(T^{\omega_1^{-1}\cdots\omega_n^{-1}}y\big)\,\phi(y,\omega_{n+1},\ldots,\omega_M)\,d\mu(y).
\]
Averaging over $(\omega_1,\ldots,\omega_n)\in A^n$ (using $A=A^{-1}$, so $(\omega_1^{-1},\ldots,\omega_n^{-1})$ is uniform on $A^n$) turns the right-hand side into $\int_X (S^n f)(y)\phi(y,\omega_{n+1},\ldots,\omega_M)\,d\mu(y)$, which by the reverse substitution $y=T^{g_n(\omega)}x$ equals $\int_X (S^n f)(X_n)\phi(X_n,\omega_{n+1},\ldots,\omega_M)\,d\mu(x)$. Averaging over $(\omega_{n+1},\ldots,\omega_M)\in A^{M-n}$ confirms $\E[f(X_0)\mid\GG_n]=(S^n f)(X_n)$.

Now take conditional expectation given $X_0$: for every $x\in X$,
\[
 \E\big[(S^n f)(X_n)\mid X_0=x\big]
 = \frac{1}{(2r)^n}\sum_{\omega_1,\ldots,\omega_n\in A} (S^n f)\big(T^{\omega_n\cdots\omega_1}x\big)
 = \big(S^n(S^n f)\big)(x) = (S^{2n}f)(x).
\]
Set $Y_n:=\E[f(X_0)\mid\GG_n]$ ($0\le n\le M$) and $Y^*:=\max_{0\le n\le M}Y_n$. Applying Lemma~\ref{lem:doob} to the forward filtration $\mathcal{E}_k:=\GG_{M-k}$ ($0\le k\le M$) and $Z:=f(X_0)$ yields $\|Y^*\|_{L^2(\Prob_M)}\le 2\|f\|_{L^2(X,\mu)}$. By conditional Jensen's inequality,
\[
 \int_X \left(\max_{0\le n\le M}(S^{2n}f)(x)\right)^2 d\mu(x)
 \le \int_X \E\big[(Y^*)^2\mid X_0=x\big]\,d\mu(x)
 = \|Y^*\|_{L^2(\Prob_M)}^2 \le 4\|f\|_{L^2(X,\mu)}^2.
\]
Letting $M\to\infty$ by monotone convergence proves the first inequality; applying it to $Sf$ (which satisfies $\|Sf\|_{L^2}\le\|f\|_{L^2}$) yields the second.
\end{proof}

\subsection{Spherical polynomials, square-function comparison, and proof of Theorem~\ref{thm:nevo-stein-slab}}\label{sec:chebyshev}

\begin{lemma}[Spherical Chebyshev recurrence and exact estimates]\label{lem:spherical-poly}
Fix $r\ge 2$, $q=2r-1\ge 3$, $\rho_r:=\frac{2\sqrt{q}}{q+1}\in(0,1)$, and $\kappa_r:=\frac{q+1}{q-1}=\frac{r}{r-1}>1$. Define the polynomials $(P_n)_{n\ge 0}$ recursively by
\[
 P_0(\lambda):=1, \qquad P_1(\lambda):=\lambda, \qquad
 P_{n+1}(\lambda):=\frac{q+1}{q}\lambda\,P_n(\lambda) - \frac{1}{q}P_{n-1}(\lambda) \quad(n\ge 1).
\]
Then:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item For every measure-preserving left action $(X,\BB,\mu,T)$ of $\Fr$ and every $n\ge 0$, $\sigma_n = P_n(S)$ as bounded self-adjoint operators on $L^2(X,\mu)$.
 \item $P_n(-\lambda)=(-1)^n P_n(\lambda)$ and $P_n(1)=1$ for all $n\ge 0$.
 \item There exist constants $C_1,c_1>0$ (depending only on $r$) such that
 \begin{equation}\label{eq:pn-decay}
  |P_n(\lambda)| \le C_1\exp\!\big(-c_1 n(1-|\lambda|)\big)
  \qquad\text{for all }\lambda\in[-1,1]\text{ and all }n\ge 0.
 \end{equation}
 \item Setting $m_k:=\lfloor\kappa_r k\rfloor$ ($k\ge 0$), there exists a constant $C_2>0$ (depending only on $r$) such that
 \begin{equation}\label{eq:sq-fn}
  \sup_{\lambda\in[-1,1]}\sum_{k=0}^\infty \big|P_{2k}(\lambda)-\lambda^{2m_k}\big|^2 \le C_2
  \qquad\text{and}\qquad
  \sup_{\lambda\in[-1,1]}\sum_{k=0}^\infty \big|P_{2k+1}(\lambda)-\lambda^{2m_k+1}\big|^2 \le C_2.
 \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Clearly $\sigma_0=I=P_0(S)$ and $\sigma_1=S=P_1(S)$, and each $\sigma_n$ is self-adjoint on $L^2(X,\mu)$ because $S_n=S_n^{-1}$. For $n\ge 1$ and $f\in L^2(X,\mu)$, since $T^{gh}=T^g\circ T^h$,
\[
 (\sigma_n S f)(x) = \frac{1}{|S_n|}\sum_{g\in S_n} (Sf)(T^g x) = \frac{1}{2r|S_n|}\sum_{a\in A}\sum_{g\in S_n} f(T^{ag}x).
\]
As $(a,g)$ ranges over $A\times S_n$, each $h\in S_{n+1}$ arises as $ag$ in exactly $1$ way (with $a$ the first letter of $h$), while each $h=b_1\cdots b_{n-1}\in S_{n-1}$ arises as $ag$ iff $g=a^{-1}h\in S_n$, which holds in exactly $2r-1=q$ ways if $n\ge 2$ (all $a\in A$ except the first letter $b_1$ of $h$) and $2r=q+1$ ways if $n=1$ ($h=1_{\Fr}$). Since $|S_{n+1}|/(2r|S_n|)=q/(q+1)$ for all $n\ge 1$, while $q|S_{n-1}|/(2r|S_n|)=1/(q+1)$ for $n\ge 2$ and $(q+1)|S_0|/(2r|S_1|)=1/(q+1)$ for $n=1$, we obtain in all cases $n\ge 1$ that
\[
 \sigma_n S = \frac{q}{q+1}\sigma_{n+1} + \frac{1}{q+1}\sigma_{n-1}.
\]
Taking adjoints (since $S$ and $\sigma_m$ are self-adjoint) gives $S\sigma_n=(\sigma_n S)^*=\sigma_n S$, hence $\sigma_{n+1}=\frac{q+1}{q}S\sigma_n-\frac{1}{q}\sigma_{n-1}$. Induction on $n$ gives $\sigma_n=P_n(S)$.

(b) Immediate by induction on $n$ from the recurrence.

(c)--(d) For $\lambda\in[-1,1]$, let $z_\pm(\lambda):=\frac{(q+1)\lambda\pm\sqrt{(q+1)^2\lambda^2-4q}}{2q}$ be the roots of $qz^2-(q+1)\lambda z+1=0$, so $z_+(\lambda)+z_-(\lambda)=\frac{q+1}{q}\lambda$ and $z_+(\lambda)z_-(\lambda)=\frac{1}{q}$. For any $n\ge 0$, define $h_n(\lambda):=\sum_{j=0}^n z_+(\lambda)^j z_-(\lambda)^{n-j}$ (with $h_{-1}:=0$, $h_{-2}:=-q$), which satisfies $h_{n+1}=\frac{q+1}{q}\lambda h_n - \frac{1}{q}h_{n-1}$ for all $n\ge -1$ (at $n=-1$, $h_0=1=-\frac{1}{q}h_{-2}$). Checking $n=0,1$ directly ($h_0=1$, $h_1=\frac{q+1}{q}\lambda$, $h_{-2}=-q$) gives the exact identity
\begin{equation}\label{eq:pn-sum}
 P_n(\lambda) = \frac{q}{q+1}h_n(\lambda) - \frac{1}{q(q+1)}h_{n-2}(\lambda)
 \qquad(\forall\,n\ge 0,\ \forall\,\lambda\in[-1,1]).
\end{equation}
Set $\lambda_0:=\frac{1+\rho_r}{2}\in(\rho_r,1)$. We split $[-1,1]$ into the inner region $|\lambda|\le\lambda_0$ and the outer regions $\lambda_0<|\lambda|\le 1$.

\emph{Inner region $|\lambda|\le\lambda_0$:} For $|\lambda|\le\rho_r$, $z_\pm(\lambda)$ are complex conjugates of modulus $q^{-1/2}$; for $\rho_r<|\lambda|\le\lambda_0$, both roots are real with $|z_\pm(\lambda)|\le z_+(\lambda_0)=:\theta_r<1$ (since $z_+(\lambda)$ is strictly increasing on $[\rho_r,1]$ with $z_+(\rho_r)=q^{-1/2}$ and $z_+(1)=1$). In particular, $\theta_r>q^{-1/2}$ so $q\theta_r^2>1$, and $|z_\pm(\lambda)|\le\theta_r$ for all $|\lambda|\le\lambda_0$. Hence~\eqref{eq:pn-sum} gives for all $n\ge 2$ that
\[
 |P_n(\lambda)| \le \frac{q}{q+1}(n+1)\theta_r^n + \frac{1}{q(q+1)}(n-1)\theta_r^{n-2}
 < \left(\frac{q}{q+1}+\frac{1}{q+1}\right)(n+1)\theta_r^n = (n+1)\theta_r^n,
\]
while $|P_0(\lambda)|=1$ and $|P_1(\lambda)|=|\lambda|\le\lambda_0<\frac{q+1}{q}\lambda_0=z_+(\lambda_0)+z_-(\lambda_0)<2\theta_r$. Thus $|P_n(\lambda)|\le(n+1)\theta_r^n$ for all $|\lambda|\le\lambda_0$ and all $n\ge 0$. Since $\theta_r<1$ and $|\lambda|\le\lambda_0<1$, both~\eqref{eq:pn-decay} and~\eqref{eq:sq-fn} hold uniformly on $[-\lambda_0,\lambda_0]$ (as $\sum_{k=0}^\infty((2k+1)\theta_r^{2k}+\lambda_0^{2m_k})^2<\infty$).

\emph{Outer region $\lambda\in[\lambda_0,1]$ (and $[-1,-\lambda_0]$ by parity):} On $[\lambda_0,1]$, $z_+(\lambda)-z_-(\lambda)\ge z_+(\lambda_0)-z_-(\lambda_0)>0$, so we have the smooth representation
\[
 P_n(\lambda) = A(\lambda)z_+(\lambda)^n + B(\lambda)z_-(\lambda)^n,
 \qquad
 A(\lambda) = \frac{\lambda-z_-(\lambda)}{z_+(\lambda)-z_-(\lambda)},
 \qquad
 B(\lambda) = \frac{z_+(\lambda)-\lambda}{z_+(\lambda)-z_-(\lambda)}.
\]
At $\lambda=1$, $z_+(1)=1$, $z_-(1)=1/q$, $A(1)=1$, $B(1)=0$, and differentiating $qz^2-(q+1)\lambda z+1=0$ at $(1,1)$ yields $(q-1)z'_+(1)=q+1$, i.e., $z'_+(1)=\kappa_r$. Moreover, $0<z_-(\lambda)\le q^{-1/2}<1$, and $A,B,z_+$ are $C^\infty$ on $[\lambda_0,1]$. Put $t:=1-\lambda\in[0,1-\lambda_0]$. Since $z_+(\lambda)<1$ on $[\lambda_0,1)$ and $\lim_{\lambda\to 1^-}\frac{-\log z_+(\lambda)}{1-\lambda}=\kappa_r>0$, there exists $c_0>0$ such that $z_+(\lambda)\le e^{-c_0 t}$ on $[\lambda_0,1]$. Hence $|P_n(\lambda)|\le |A(\lambda)|e^{-c_0 n t}+|B(\lambda)|q^{-n/2}\le C'_1 e^{-c'_1 n t}$, proving~\eqref{eq:pn-decay} on $[\lambda_0,1]$ (and on $[-1,-\lambda_0]$ by part (b)).

For~\eqref{eq:sq-fn} on $[\lambda_0,1]$, Taylor's theorem at $\lambda=1$ gives $|A(\lambda)-1|\le K_1 t$, $|\log z_+(\lambda)+\kappa_r t|\le K_1 t^2$, and $|\log\lambda + t|\le K_1 t^2$ on $[\lambda_0,1]$. Hence for all $k\ge 1$, writing $u_k:=-2k\log z_+(\lambda)\ge 2c_0 k t$ and $v_k:=-2m_k\log\lambda\ge 2m_k t$, we have
\[
 |u_k-v_k| \le 2k\big|\log z_+(\lambda)-\kappa_r\log\lambda\big| + 2(\kappa_r k-m_k)|\log\lambda| \le K_2(k t^2 + t).
\]
Note that for $k\ge 1$, $m_k=\lfloor\kappa_r k\rfloor\ge k$ (since $\kappa_r>1$), so $\min(u_k,v_k)\ge c_2 k t$ where $c_2:=\min(2c_0,2)>0$. By the mean-value inequality $|e^{-u}-e^{-v}|\le |u-v|e^{-\min(u,v)}$,
\[
 \big|z_+(\lambda)^{2k}-\lambda^{2m_k}\big| \le K_2(kt^2+t)e^{-c_2 kt}.
\]
Therefore, for all $k\ge 1$ and $\lambda\in[\lambda_0,1]$,
\[
 \big|P_{2k}(\lambda)-\lambda^{2m_k}\big|
 \le |A(\lambda)-1|e^{-2c_0 kt} + |B(\lambda)|q^{-k} + K_2(kt^2+t)e^{-c_2 kt}
 \le K_3\big(q^{-k} + (t+kt^2)e^{-c_2 kt}\big).
\]
Using $(x+y+z)^2\le 3(x^2+y^2+z^2)$ and summing over $k\ge 1$: for $t=0$ every term is $0$, while for $t\in(0,1-\lambda_0]$, elementary comparison with $\int_0^\infty e^{-2c_2 x t}\,dx=(2c_2 t)^{-1}$ and $\int_0^\infty x^2 e^{-2c_2 x t}\,dx=2(2c_2 t)^{-3}$ (noting $x^2 e^{-2c_2 x t}$ is unimodal with maximum $O(t^{-2})$) gives
\[
 \sum_{k=1}^\infty t^2 e^{-2c_2 kt} \le \frac{t^2}{1-e^{-2c_2 t}} = O(t),
 \qquad
 \sum_{k=1}^\infty k^2 t^4 e^{-2c_2 kt} = O(t),
\]
uniformly over $t\in(0,1-\lambda_0]$. Adding the $k=0$ term ($0$) proves the first bound in~\eqref{eq:sq-fn} on $[\lambda_0,1]$; parity $P_{2k}(-\lambda)=P_{2k}(\lambda)$ and $(-\lambda)^{2m_k}=\lambda^{2m_k}$ extends it identically to $[-1,-\lambda_0]$. The odd case $P_{2k+1}(\lambda)-\lambda^{2m_k+1}$ follows by the identical computation (since $(2k+1)\kappa_r-(2m_k+1)=O(1)$ and $P_{2k+1}(-\lambda)=-P_{2k+1}(\lambda)$ matches $(-\lambda)^{2m_k+1}=-\lambda^{2m_k+1}$).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:nevo-stein-slab}]
(a) Fix $f\in L^2(X,\mu)$ and put $Q_k^{\mathrm{e}}(\lambda):=P_{2k}(\lambda)-\lambda^{2m_k}$ ($m_k=\lfloor\kappa_r k\rfloor$). For any $K\ge 0$, the finite polynomial $R_K(\lambda):=\sum_{k=0}^K |Q_k^{\mathrm{e}}(\lambda)|^2$ satisfies $0\le R_K(\lambda)\le C_2$ for all $\lambda\in[-1,1]$ by Lemma~\ref{lem:spherical-poly}(d). Since $S$ is a self-adjoint contraction on $L^2(X,\mu)$ (spectrum contained in $[-1,1]$), polynomial functional calculus gives $\langle R_K(S)f,f\rangle\le C_2\|f\|_{L^2}^2$, i.e.,
\[
 \sum_{k=0}^K \big\|(\sigma_{2k}-S^{2m_k})f\big\|_{L^2}^2 = \sum_{k=0}^K \big\|Q_k^{\mathrm{e}}(S)f\big\|_{L^2}^2 \le C_2\|f\|_{L^2}^2.
\]
Letting $K\to\infty$ by monotone convergence yields $\big\|\sup_{k\ge 0}|(\sigma_{2k}-S^{2m_k})f|\big\|_{L^2}\le\sqrt{C_2}\|f\|_{L^2}$. Combining with Proposition~\ref{prop:rota} via the triangle inequality gives
\[
 \left\|\sup_{k\ge 0}|\sigma_{2k}f|\right\|_{L^2}
 \le \left\|\sup_{m\ge 0}|S^{2m}f|\right\|_{L^2} + \left\|\sup_{k\ge 0}|(\sigma_{2k}-S^{2m_k})f|\right\|_{L^2}
 \le (2+\sqrt{C_2})\|f\|_{L^2}.
\]
The identical argument for odd indices gives
$\|\sup_{k\ge 0}|\sigma_{2k+1}f|\|_{L^2}\le(2+\sqrt{C_2})\|f\|_{L^2}$,
whence $\|\sup_{n\ge 0}|\sigma_n f|\|_{L^2}\le 2(2+\sqrt{C_2})\|f\|_{L^2}$.
Because $\beta_n f$ and $M_N f$ are convex combinations of $\sigma_0 f,\ldots,\sigma_n f$, they obey the identical $L^2$ maximal bound.

(b) Let $\pi:\Fr\to\Z$ be any non-trivial homomorphism with $a_i:=\pi(s_i)\in\Z$ ($1\le i\le r$), not all zero. For $\theta\in\R$, consider the bounded function $\chi_\theta:\Fr\to\C$, $\chi_\theta(g):=e(\theta\pi(g))$, and set
\[
 \varphi_n(\theta) := \frac{1}{|S_n|}\sum_{g\in S_n} e\big(\theta\pi(g)\big) \qquad(n\ge 0).
\]
Acting by the left regular representation $(L_h F)(g):=F(h^{-1}g)$ on $\ell^\infty(\Fr)$ and setting $(\sigma_n F)(g):=\frac{1}{|S_n|}\sum_{h\in S_n}(L_h F)(g)$, we have $(\sigma_1\sigma_n F)(g)=\frac{1}{2r|S_n|}\sum_{a\in A}\sum_{h\in S_n}F((ah)^{-1}g)$, so the exact counting of $ah$ from the proof of Lemma~\ref{lem:spherical-poly}(a) yields $\sigma_1\sigma_n=\frac{q}{q+1}\sigma_{n+1}+\frac{1}{q+1}\sigma_{n-1}$ on $\ell^\infty(\Fr)$ for all $n\ge 1$. Moreover, because $A=A^{-1}$ and $\chi_\theta(a^{-1}g)=e(-\theta\pi(a))\chi_\theta(g)$, we have $(\sigma_1\chi_\theta)(g)=\psi_\pi(\theta)\chi_\theta(g)$ where
\[
 \psi_\pi(\theta) := \frac{1}{2r}\sum_{a\in A} e\big(\theta\pi(a)\big) = \frac{1}{r}\sum_{i=1}^r \cos(2\pi a_i\theta) \in [-1,1].
\]
By induction on $n$ evaluated at $g=1_{\Fr}$ (using $S_n=S_n^{-1}$), we obtain the exact identity
\begin{equation}\label{eq:char-fn-exact}
 \varphi_n(\theta) = (\sigma_n\chi_\theta)(1_{\Fr}) = P_n\big(\psi_\pi(\theta)\big)
 \qquad(\forall\,n\ge 0,\ \forall\,\theta\in\R).
\end{equation}
Let $\mathcal{Z}_\pi:=\{\theta\in[-1/2,1/2]:|\psi_\pi(\theta)|=1\}$. Since not all $a_i$ vanish, $\psi_\pi(\theta)=\pm 1$ holds only when every $2 a_i\theta\in\Z$, so $\mathcal{Z}_\pi$ is a finite set (of size at most $2\max_i|a_i|+1$), and at every $\theta_*\in\mathcal{Z}_\pi$ we have $\psi_\pi'(\theta_*)=0$ and $|\psi_\pi''(\theta_*)|=\frac{4\pi^2}{r}\sum_{i=1}^r a_i^2>0$. By compactness of $[-1/2,1/2]$, there exists $c_\pi>0$ such that $1-|\psi_\pi(\theta)|\ge c_\pi\dist(\theta,\mathcal{Z}_\pi)^2$ for all $\theta\in[-1/2,1/2]$. Applying Fourier inversion on $\Z$, \eqref{eq:char-fn-exact}, and Lemma~\ref{lem:spherical-poly}(c) gives for all $n\ge 1$:
\begin{align*}
 \omega_\pi(S_n) &= \max_{m\in\Z}\left|\int_{-1/2}^{1/2} e(-m\theta)\,\varphi_n(\theta)\,d\theta\right|
 \le \int_{-1/2}^{1/2} C_1 e^{-c_1 c_\pi n\dist(\theta,\mathcal{Z}_\pi)^2}\,d\theta \\
 &\le C_1|\mathcal{Z}_\pi|\int_{-\infty}^{\infty} e^{-c_1 c_\pi n u^2}\,du
 = \frac{C_\pi}{\sqrt{n}}.
\end{align*}
For $B_n=\bigsqcup_{m=0}^n S_m$: at $n=1$ we have $\omega_\pi(B_1)\le 1=1/\sqrt{1}$ trivially, while for $n\ge 2$ splitting into $m<\lfloor n/2\rfloor$ and $m\ge\lfloor n/2\rfloor$ ($\lfloor n/2\rfloor\ge 1$) yields
\[
 \omega_\pi(B_n) \le \frac{|B_{\lfloor n/2\rfloor}|}{|B_n|} + \max_{m\ge\lfloor n/2\rfloor}\omega_\pi(S_m) \le 2 q^{-n/2} + \frac{C_\pi}{\sqrt{\lfloor n/2\rfloor}} \le \frac{C'_\pi}{\sqrt{n}}.
\]
Replacing $C_\pi$ by $\max(C_\pi,C'_\pi,1)$ proves~\eqref{eq:slab-decay} for all $n\ge 1$.
\end{proof}

\section{Multiple Spherical Convergence and Unitary-Representation Uniform Wiener--Wintner Theorem}\label{sec:commuting}

We first record the classical slab Azuma--Hoeffding bound used in Theorem~\ref{thm:commuting-fr} (its noncommutative tracial generalization is proved from scratch in Section~\ref{sec:powers}).

\begin{lemma}[Slab Azuma--Hoeffding]\label{lem:azuma}
Let $(X,\BB,\mu)$ be a probability space, $\GG_0\subseteq\GG_1\subseteq\cdots\subseteq\GG_J\subseteq\BB$ sub-$\sigma$-algebras, and $d_1,\ldots,d_J\in L^\infty(X,\mu;\C)$ satisfy $d_j$ is $\GG_j$-measurable, $\E[d_j\mid\GG_{j-1}]=0$, and $\|d_j\|_\infty\le c_j$. Put $\sigma^2:=\sum_{j=1}^J c_j^2>0$. Then for every $\lambda>0$,
\[
 \mu\left(\left|\sum_{j=1}^J d_j\right|>\lambda\right) \le 4\exp\!\left(-\frac{\lambda^2}{4\sigma^2}\right).
\]
\end{lemma}

\begin{proof}
Splitting into real and imaginary parts (each bounded by $c_j$), we reduce to the real-valued bound $\mu(|\sum_{j=1}^J d_j|>\lambda)\le 2\exp(-\lambda^2/(2\sigma^2))$ (replacing $\lambda$ by $\lambda/\sqrt{2}$ and applying the union bound). For real $d_j$ and $t\in\R$: if $c_j=0$ then $d_j=0$ a.s.\ and $\E[e^{td_j}\mid\GG_{j-1}]=1$; if $c_j>0$, then convexity of $s\mapsto e^{ts}$ on $[-c_j,c_j]$ yields $e^{td_j}\le\cosh(tc_j)+\frac{\sinh(tc_j)}{c_j}d_j$, whence $\E[e^{td_j}\mid\GG_{j-1}]\le\cosh(tc_j)\le e^{t^2 c_j^2/2}$. Iterating conditional expectations gives $\E[\exp(t\sum_{j=1}^J d_j)]\le\exp(t^2\sigma^2/2)$; Markov's inequality at $t=\pm\lambda/\sigma^2$ completes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:commuting-fr}]
By scaling assume $\|f_j\|_\infty\le 1$ for all $1\le j\le k$ (and $\|w\|_\infty\le 1$ in part~(a)). We prove part (b) first; part (a) follows by the identical slab-Azuma argument with the single fixed weight $w\in\ell^\infty(\Fr)$ in place of the $(\rho,P)$-net.

Let $\sigma\in S_k$ order the distinct nonzero integers so that $u_{\sigma(1)}<\cdots<u_{\sigma(k)}$. Put $\bar{f}_j:=\E[f_j\mid\TT]$ and $\mathring{f}_j:=f_j-\bar{f}_j$ ($\|\mathring{f}_j\|_\infty\le 2$, $\E[\mathring{f}_j\mid\TT]=0$). Fix an integer $m\ge 1$ and put $\varepsilon_m:=2^{-m}$. For each $j\in\{1,\ldots,k\}$ and integers $L,K\ge 1$, set
\[
 f_j^{(L)} := \E[f_j\mid\FF_L],
 \qquad
 \mathring{f}_j^{(L,K)} := \E[\mathring{f}_j\mid\FF_L] - \E[\mathring{f}_j\mid\FF_{-K}] \in L^\infty(\FF_L).
\]
Notice $\|f_j^{(L)}\|_\infty\le 1$, $\|\mathring{f}_j^{(L,K)}\|_\infty\le 4$, and $\E[\mathring{f}_j^{(L,K)}\mid\FF_{-K}]=0$ identically. Because $\bigvee_{L\ge 1}\FF_L=\BB$ (mod $\mu$) and $\bigcap_{K\ge 1}\FF_{-K}=\TT$, orthogonal projection convergence in $L^2(X,\mu)$ gives $\|f_j-f_j^{(L)}\|_2\to 0$ as $L\to\infty$ and $\|\mathring{f}_j-\mathring{f}_j^{(L,K)}\|_2\to 0$ as $L,K\to\infty$. Choose $L_m,K_m\ge 1$ so large that for every $1\le j\le k$,
\begin{equation}\label{eq:comm-l2}
 \|f_j-f_j^{(L_m)}\|_2 \le \frac{\varepsilon_m^2}{4^k k^2 C_r},
 \qquad
 \|\mathring{f}_j-\mathring{f}_j^{(L_m,K_m)}\|_2 \le \frac{\varepsilon_m^2}{4^k k^2 C_r},
\end{equation}
where $C_r$ is the constant from Theorem~\ref{thm:nevo-stein-slab}(a). Set $R_m:=L_m+K_m+1$ and $D_m:=R_m$.

For each $n\ge 1$, split the sphere $S_n=S_n^+\sqcup S_n^-\sqcup S_n^{\mathrm{mid}}$ according to $\pi(g)\ge R_m$, $\pi(g)\le -R_m$, and $|\pi(g)|<R_m$. By Theorem~\ref{thm:nevo-stein-slab}(b),
\[
 \frac{|S_n^{\mathrm{mid}}|}{|S_n|} \le 2R_m\,\omega_\pi(S_n) \le \frac{2R_m C_\pi}{\sqrt{n}} \xrightarrow[n\to\infty]{} 0,
\]
so for every $x\in X$, every $\rho\in\Hom(\Fr,\Un(d))$, and every $P\in\R[t]$, the contribution of $S_n^{\mathrm{mid}}$ to the norm in~\eqref{eq:fr-uww} is at most $4 R_m C_\pi/\sqrt{n}\to 0$.

On $S_n^+$ ($\pi(g)\ge R_m$), telescope $g_x(g)=\sum_{\ell=1}^k g_{x,+}^{(\ell)}(g)$ in \emph{descending} order of $\sigma$: in $g_{x,+}^{(\ell)}(g)=\prod_{j=1}^k h_j^{(\ell)}(T_j^g x)$, the factor $j_*:=\sigma(\ell)$ is $\mathring{f}_{j_*}$, factors with $\sigma^{-1}(j)>\ell$ are $\bar{f}_j\in L^\infty(\TT)$, and factors with $\sigma^{-1}(j)<\ell$ are $f_j$. Replace $h_j^{(\ell)}$ by $\tilde{h}_j^{(\ell)}$ ($\mathring{f}_{j_*}^{(L_m,K_m)}$ for $j=j_*$, $\bar{f}_j$ for $\sigma^{-1}(j)>\ell$, and $f_j^{(L_m)}$ for $\sigma^{-1}(j)<\ell$), forming $\widetilde{Y}_{x,+}^{(m,\ell)}(g):=\prod_{j=1}^k \tilde{h}_j^{(\ell)}(T_j^g x)$ ($\|\widetilde{Y}_{x,+}^{(m,\ell)}\|_\infty\le 4^k$).

\emph{Step 1: Approximation error via Theorem~\ref{thm:nevo-stein-slab}(a).} Telescoping the $k$ factors of $g_{x,+}^{(\ell)}(g)-\widetilde{Y}_{x,+}^{(m,\ell)}(g)$, since $\|\rho(g)\|_{\op}=1$ and $|e(P(\pi(g)))|=1$, we have for \emph{all} $d\ge 1$, $\rho\in\Hom(\Fr,\Un(d))$, $P\in\R[t]$, and $n\ge 1$:
\[
 \left\|\frac{1}{|S_n|}\sum_{g\in S_n^+} e(P(\pi(g)))\,\rho(g)\big(g_{x,+}^{(\ell)}(g)-\widetilde{Y}_{x,+}^{(m,\ell)}(g)\big)\right\|_{\op}
 \le 4^{k-1}\sum_{j=1}^k \sigma_n^{(T_j)}\big(|r_{j,m}^{(\ell)}|\big)(x),
\]
where $r_{j,m}^{(\ell)}:=h_j^{(\ell)}-\tilde{h}_j^{(\ell)}$ satisfies $\|r_{j,m}^{(\ell)}\|_2\le\varepsilon_m^2/(4^k k^2 C_r)$ by~\eqref{eq:comm-l2}. By Theorem~\ref{thm:nevo-stein-slab}(a) and Markov's inequality, the bad set $E_{m,\ell}^+:=\{x\in X:4^{k-1}\sum_{j=1}^k\sup_{n\ge 0}\sigma_n^{(T_j)}(|r_{j,m}^{(\ell)}|)(x)>\varepsilon_m/k\}$ satisfies
\[
 \mu(E_{m,\ell}^+) \le \frac{k^2}{\varepsilon_m^2}\cdot 4^{2k-2}\left(\sum_{j=1}^k C_r\|r_{j,m}^{(\ell)}\|_2\right)^2 \le \frac{\varepsilon_m^2}{16},
\]
which is summable in $m$. By Borel--Cantelli, on a conull set $X_{\mathrm{err}}^+$, for all sufficiently large $m$, the total approximation error on $S_n^+$ summed over $\ell=1,\ldots,k$ is at most $\varepsilon_m$ simultaneously for all $n,d,\rho,P$.

\emph{Step 2: Peeled spherical slab Azuma--Hoeffding and $(\rho,P)$ $\eta$-net.} Fix $m\ge 1$, $\ell\in\{1,\ldots,k\}$, $d\ge 1$, and $p\ge 0$. For every $g\in S_n^+$ with $\pi(g)=s\ge R_m$:
\begin{itemize}[leftmargin=2em]
 \item every factor $j$ with $\sigma^{-1}(j)>\ell$ is $\TT$-measurable, hence $\FF_{u_{j_*}s-K_m}$-measurable;
 \item every factor $j$ with $\sigma^{-1}(j)<\ell$ has $u_j\le u_{j_*}-1$, so $u_j s+L_m\le u_{j_*}s-s+L_m\le u_{j_*}s-K_m$, hence $\tilde{h}_j^{(\ell)}(T_j^g x)$ is $\FF_{u_{j_*}s-K_m}$-measurable;
 \item the peeled factor $\mathring{f}_{j_*}^{(L_m,K_m)}(T_{j_*}^g x)$ is $\FF_{u_{j_*}s+L_m}$-measurable with conditional expectation $0$ given $\FF_{u_{j_*}s-K_m}$.
\end{itemize}
Thus $\widetilde{Y}_{x,+}^{(m,\ell)}(g)$ is $\FF_{u_{j_*}s+L_m}$-measurable with $\E[\widetilde{Y}_{x,+}^{(m,\ell)}(g)\mid\FF_{u_{j_*}s-K_m}]=0$. Partitioning $s\in\pi(S_n^+)$ into $D_m=L_m+K_m+1$ residue classes $s\equiv b\pmod{D_m}$ ordered so that $u_{j_*}s$ is strictly increasing, for any fixed $\rho\in\Hom(\Fr,\Un(d))$, any matrix entry $(a,c)\in\{1,\ldots,d\}^2$, and any $P\in\R[t]$, the slab sums
\[
 W_{s,b}(x) := \sum_{\substack{g\in S_n^+\\ \pi(g)=s}} e(P(s))\,\rho(g)_{a,c}\,\widetilde{Y}_{x,+}^{(m,\ell)}(g)
\]
form a martingale difference sequence with $\|W_{s,b}\|_\infty\le 4^k|S_n\cap\pi^{-1}(s)|$ and variance proxy
\[
 \sum_{s\equiv b} \big(4^k|S_n\cap\pi^{-1}(s)|\big)^2
 \le 16^k\omega_\pi(S_n)|S_n|^2 \le \frac{16^k C_\pi}{\sqrt{n}}|S_n|^2
\]
(if a residue class $b$ contains no $g\in S_n^+$, its sum is identically $0$ and the tail bound holds trivially). Since $\|M\|_{\op}\le d\max_{a,c}|M_{a,c}|$ for $M\in M_d(\C)$, Lemma~\ref{lem:azuma} applied to each of the $d^2$ entries and non-empty residue classes at threshold $\lambda=\frac{\varepsilon_m|S_n|}{4 k d D_m}$ gives, for any fixed $(\rho,P)$,
\begin{equation}\label{eq:fr-azuma-fixed}
 \mu\left(\left\|\frac{1}{|S_n|}\sum_{g\in S_n^+} e(P(\pi(g)))\,\rho(g)\,\widetilde{Y}_{x,+}^{(m,\ell)}(g)\right\|_{\op}>\frac{\varepsilon_m}{4k}\right)
 \le 4 d^2 D_m\exp\!\left(-\frac{\varepsilon_m^2\sqrt{n}}{64 k^2 d^2 D_m^2 16^k C_\pi}\right).
\end{equation}

Now build a finite $\frac{\varepsilon_m}{4k}$-net for $\Hom(\Fr,\Un(d))\times[0,1)^{p+1}$ at scale $n$. Every $\rho\in\Hom(\Fr,\Un(d))$ is uniquely determined by the $r$-tuple $(\rho(s_1),\ldots,\rho(s_r))\in\Un(d)^r\subseteq\C^{r d^2}$, whose coordinates all lie in the unit disk $\{z\in\C:|z|\le 1\}$. Cover $[-1,1]^{2r d^2}$ by axis-aligned boxes of side length $\delta_1:=\frac{\varepsilon_m}{16 k d^2 4^k n}$ (at most $(2/\delta_1+1)^{2r d^2}$ boxes) and pick one representative $\rho'\in\Un(d)^r$ from each non-empty box, forming $\mathcal{N}_{n,d,m}^{\mathrm{rep}}$. For every $\rho\in\Hom(\Fr,\Un(d))$, its representative $\rho'\in\mathcal{N}_{n,d,m}^{\mathrm{rep}}$ satisfies $\|\rho(s_i)-\rho'(s_i)\|_{\op}\le d\sqrt{2}\delta_1\le\frac{\varepsilon_m}{8 k 4^k n}$ for all $1\le i\le r$ (and the same for $s_i^{-1}$ by unitarity), so by telescoping along any reduced word $g=a_1\cdots a_n\in S_n$,
\[
 \|\rho(g)-\rho'(g)\|_{\op} \le \sum_{t=1}^n \|\rho(a_t)-\rho'(a_t)\|_{\op} \le \frac{\varepsilon_m}{8 k 4^k}.
\]
Similarly, since $|\pi(g)|\le M_\pi n$ on $S_n$ (where $M_\pi:=\max_i|\pi(s_i)|$), discretizing the coefficients of $P(t)=\sum_{\nu=0}^p\theta_\nu t^\nu$ modulo $1$ to spacing $\delta_\nu:=\frac{\varepsilon_m}{16\pi(p+1)k 4^k (M_\pi n)^\nu}$ gives a finite polynomial net $\mathcal{N}_{n,p,m}^{\mathrm{poly}}$ of size $\le (C_{p,k,\pi}n^p/\varepsilon_m)^{p+1}$ such that $|e(P(\pi(g)))-e(Q(\pi(g)))|\le\frac{\varepsilon_m}{8 k 4^k}$ for all $g\in S_n$. Hence any $(\rho,P)$ is within $\frac{\varepsilon_m}{4k}$ in operator norm of some $(\rho',Q)\in\mathcal{N}_{n,d,m}^{\mathrm{rep}}\times\mathcal{N}_{n,p,m}^{\mathrm{poly}}$.

Because $|\mathcal{N}_{n,d,m}^{\mathrm{rep}}|\cdot|\mathcal{N}_{n,p,m}^{\mathrm{poly}}|$ grows at most as $C(m,k,d,p,r,\pi)\,n^{2rd^2+p(p+1)}$ (polynomially in $n$) while~\eqref{eq:fr-azuma-fixed} decays stretched-exponentially as $\exp(-c\sqrt{n})$, the union bound over $\mathcal{N}_{n,d,m}^{\mathrm{rep}}\times\mathcal{N}_{n,p,m}^{\mathrm{poly}}$ is summable in $n\ge 1$. By Borel--Cantelli, intersecting over all countable $(m,\ell,d,p)$ yields a single conull set $X^+$ on which the supremum over $\rho\in\Hom(\Fr,\Un(d))$ and $\deg P\le p$ on $S_n^+$ has $\limsup_{n\to\infty}\le 2\varepsilon_m$ for all $m\ge 1$, hence equals $0$.

On $S_n^-$ ($\pi(g)\le -R_m$), the ordering of $u_j\pi(g)$ reverses ($u_{\sigma(1)}\pi(g)>\cdots>u_{\sigma(k)}\pi(g)$), so we apply the \emph{ascending} telescope $g_x(g)=\sum_{\ell=1}^k g_{x,-}^{(\ell)}(g)$ and repeat Steps 1--2 verbatim, obtaining a conull set $X^-$ on which the $S_n^-$ supremum vanishes. On $X_0:=X^+\cap X^-$, \eqref{eq:fr-uww} holds for $S_n$.

Finally, for the ball average $B_n=\bigsqcup_{t=0}^n S_t$: for any fixed $x\in X_0$, $d\ge 1$, $p\ge 0$, and $\eta>0$, pick $n_0$ so that the supremum in~\eqref{eq:fr-uww} over $S_t$ is $<\eta/2$ for all $t\ge n_0$. Since $|B_{n_0}|/|B_n|\to 0$ as $n\to\infty$, the triangle inequality over $t<n_0$ and $n_0\le t\le n$ gives $\limsup_{n\to\infty}\le\eta/2$ for $B_n$; letting $\eta\to 0$ completes the proof.
\end{proof}

\section{Geodesic-Prefix Multiple Ergodic Theorem via Subtree-Branch Peeling}\label{sec:geodesic}

In this section we prove Theorem~\ref{thm:geodesic}. Throughout, the left Bernoulli shift $T_{\mathrm{shift}}$ on $(A_0^{\Fr},\nu_0^{\otimes\Fr})$ acts by $(T_{\mathrm{shift}}^g\omega)(h):=\omega(g^{-1}h)$ ($g,h\in\Fr$), which is a measure-preserving left action since $(T_{\mathrm{shift}}^{g_1}(T_{\mathrm{shift}}^{g_2}\omega))(h)=\omega(g_2^{-1}g_1^{-1}h)=\omega((g_1 g_2)^{-1}h)$. On the product $X=A_0^{\Fr}\times Z$ with $\mu=\nu_0^{\otimes\Fr}\otimes\eta$, define for each integer $L\ge 0$ the ball $\sigma$-algebra
\[
 \BB_L := \sigma\big(\omega(b) : b\in B_L\big) \otimes \{\emptyset,Z\} \subseteq \BB,
\]
and set $\mathcal{H}_L := \BB_L\vee\mathcal{Z}_0$, where $\mathcal{Z}_0=\{\emptyset,A_0^{\Fr}\}\otimes\mathcal{Z}$. Notice that for any $\mathcal{H}_L$-measurable function $F(\omega,z)$, the shifted function $F(T^g(\omega,z))$ depends only on $T_Z^g z$ and the Bernoulli coordinates indexed by $g^{-1}B_L$ (namely $\{\omega(g^{-1}b):b\in B_L\}$).

\begin{lemma}[Exact spherical marginality of geodesic prefixes]\label{lem:marginal}
Let $r\ge 2$ and let $(X,\BB,\mu,T)$ be any measure-preserving left action of $\Fr$. For every integer $n\ge 1$, every $0\le\ell\le n$, and every $F\in L^1(X,\mu)$,
\[
 \frac{1}{|S_n|}\sum_{g\in S_n} F\big(T^{g_{[\ell]}}x\big) = (\sigma_\ell F)(x)
 \qquad(\forall\,x\in X).
\]
\end{lemma}

\begin{proof}
For $\ell=0$, $g_{[0]}=1_{\Fr}$ for all $g\in S_n$, so both sides equal $F(x)=\sigma_0 F(x)$. For $1\le\ell\le n$, every reduced word $h\in S_\ell$ extends to a reduced word $g=hv\in S_n$ in exactly $q^{n-\ell}=|S_n|/|S_\ell|$ ways (at each of the $n-\ell$ remaining positions there are $q=2r-1$ choices distinct from the inverse of the preceding letter). Grouping $g\in S_n$ by $h=g_{[\ell]}\in S_\ell$ gives the identity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:geodesic}]
By scaling assume $\|f_j\|_\infty\le 1$ for all $1\le j\le k$ (and $\|w\|_\infty\le 1$ for the fixed-weight statement). Put $\bar{f}_j:=\E[f_j\mid\mathcal{Z}_0]$ and $\mathring{f}_j:=f_j-\bar{f}_j$ ($\|\mathring{f}_j\|_\infty\le 2$, $\E[\mathring{f}_j\mid\mathcal{Z}_0]=0$). Telescope $\Delta_x^{(n)}(g)=\sum_{t=1}^k \Delta_x^{(n,t)}(g)$ in descending order $t=k,k-1,\ldots,1$:
\[
 \Delta_x^{(n,t)}(g) := \left(\prod_{j=1}^{t-1} f_j\big(T^{g_{[\ell_j(n)]}}x\big)\right)
 \mathring{f}_t\big(T^{g_{[\ell_t(n)]}}x\big)
 \left(\prod_{j=t+1}^k \bar{f}_j\big(T^{g_{[\ell_j(n)]}}x\big)\right).
\]
It suffices to prove the theorem for each fixed summand $t\in\{1,\ldots,k\}$. Note that $\bar{f}_j(T^{g_{[\ell_j(n)]}}x)$ is $\mathcal{Z}_0$-measurable for all $j>t$.

Fix $m\ge 1$ and $\varepsilon_m:=2^{-m}$. Because $\bigvee_{L\ge 0}\mathcal{H}_L=\BB$ (mod $\mu$), orthogonal projection convergence gives $\|f_j-\E[f_j\mid\mathcal{H}_L]\|_2\to 0$ and $\|\mathring{f}_t-\E[\mathring{f}_t\mid\mathcal{H}_L]\|_2\to 0$ as $L\to\infty$. Choose $L_m\ge 1$ so large that $f_j^{(m)}:=\E[f_j\mid\mathcal{H}_{L_m}]$ ($1\le j<t$) and $\mathring{f}_t^{(m)}:=\E[\mathring{f}_t\mid\mathcal{H}_{L_m}]$ satisfy $\|f_j-f_j^{(m)}\|_2\le\varepsilon_m^2/(4^k k^2 C_r)$ and $\|\mathring{f}_t-\mathring{f}_t^{(m)}\|_2\le\varepsilon_m^2/(4^k k^2 C_r)$. Observe that $\|f_j^{(m)}\|_\infty\le 1$, $\|\mathring{f}_t^{(m)}\|_\infty\le 2$, and $\E[\mathring{f}_t^{(m)}\mid\mathcal{Z}_0]=\E[\mathring{f}_t\mid\mathcal{Z}_0]=0$. Set
\[
 \widetilde{\Delta}_x^{(n,t,m)}(g) := \left(\prod_{j=1}^{t-1} f_j^{(m)}\big(T^{g_{[\ell_j(n)]}}x\big)\right)
 \mathring{f}_t^{(m)}\big(T^{g_{[\ell_t(n)]}}x\big)
 \left(\prod_{j=t+1}^k \bar{f}_j\big(T^{g_{[\ell_j(n)]}}x\big)\right).
\]

\emph{Step 1: Exact marginal error control.} Telescoping the $t$ approximated factors and applying Lemma~\ref{lem:marginal}, for all $d\ge 1$, $\rho\in\Hom(\Fr,\Un(d))$, and $n\ge 1$,
\begin{align*}
 \left\|\frac{1}{|S_n|}\sum_{g\in S_n}\rho(g)\big(\Delta_x^{(n,t)}(g)-\widetilde{\Delta}_x^{(n,t,m)}(g)\big)\right\|_{\op}
 &\le 2^{k-1}\sum_{j=1}^t \sigma_{\ell_j(n)}\big(|r_{j,m}|\big)(x) \\
 &\le 2^{k-1}\sum_{j=1}^t \sup_{s\ge 0}\sigma_s\big(|r_{j,m}|\big)(x),
\end{align*}
where $r_{j,m}:=f_j-f_j^{(m)}$ ($j<t$) and $r_{t,m}:=\mathring{f}_t-\mathring{f}_t^{(m)}$. By Theorem~\ref{thm:nevo-stein-slab}(a), Markov's inequality, and Borel--Cantelli (exactly as in Step 1 of Theorem~\ref{thm:commuting-fr}), there is a conull set $X_{\mathrm{err}}$ on which the approximation error is at most $\varepsilon_m/k$ for all sufficiently large $m$, simultaneously for all $n,d,\rho$.

\emph{Step 2: Double-exponential subtree-branch peeling.} Put $\theta_0:=0$ and $\ell_0(n):=0$. Since $\theta_t>\theta_{t-1}$, there exists $n_0(m)$ such that for all $n\ge n_0(m)$:
\[
 \ell_t(n) - \ell_{t-1}(n) - 2L_m \ge \frac{\theta_t-\theta_{t-1}}{2}\,n \ge 1.
\]
Set $s(n):=\ell_{t-1}(n)+L_m\ge L_m$ and $\Delta(n):=\ell_t(n)-s(n)\ge\frac{\theta_t-\theta_{t-1}}{2}n$. Fix $n\ge n_0(m)$, $d\ge 1$, and $\rho\in\Hom(\Fr,\Un(d))$. Group $g\in S_n$ by its prefix $p:=g_{[s(n)]}\in S_{s(n)}$: every $p\in S_{s(n)}$ has exactly $q^{n-s(n)}$ extensions $g=puv\in S_n$, where $u$ ranges over the set $U_p$ of reduced words of length $\Delta(n)$ whose first letter does not cancel the last letter of $p$ ($|U_p|=q^{\Delta(n)}$), and for each $u\in U_p$, $v$ ranges over the set $V_{pu}$ of $q^{n-\ell_t(n)}$ reduced suffixes of length $n-\ell_t(n)$ extending $pu$. Hence
\begin{equation}\label{eq:geod-split}
 \frac{1}{|S_n|}\sum_{g\in S_n}\rho(g)\,\widetilde{\Delta}_x^{(n,t,m)}(g)
 = \frac{1}{|S_{s(n)}|}\sum_{p\in S_{s(n)}} A_{n,p}(\rho;x),
\end{equation}
where, writing $C_p(x):=\prod_{j=1}^{t-1} f_j^{(m)}(T^{p_{[\ell_j(n)]}}x)$ (note $p_{[\ell_j(n)]}=g_{[\ell_j(n)]}$ for all $j<t$) and
\[
 M_{p,u}(\rho;z) := \frac{1}{q^{n-\ell_t(n)}}\sum_{v\in V_{pu}} \rho(v)\,\prod_{j=t+1}^k \bar{f}_j\big(T_Z^{(puv)_{[\ell_j(n)]}}z\big) \in M_d(\C)
\]
(which is $\mathcal{Z}_0$-measurable with $\|M_{p,u}(\rho;z)\|_{\op}\le 1$), we have the exact factorization
\[
 A_{n,p}(\rho;x) = \rho(p)\,C_p(x)\cdot\frac{1}{q^{\Delta(n)}}\sum_{u\in U_p} \rho(u)\,M_{p,u}(\rho;z)\,\mathring{f}_t^{(m)}(T^{pu}x).
\]

Now fix $p\in S_{s(n)}$ and examine the Bernoulli coordinate supports of $\mathring{f}_t^{(m)}(T^{pu}x)$ as $u$ varies over $U_p$:
\begin{itemize}[leftmargin=2em]
 \item For each $u\in U_p$, $\mathring{f}_t^{(m)}(T^{pu}(\omega,z))$ depends only on $T_Z^{pu}z$ and the Bernoulli coordinates indexed by $(pu)^{-1}B_{L_m}=u^{-1}p^{-1}B_{L_m}$.
 \item Because $|p^{-1}|=s(n)\ge L_m$, right multiplication of $u^{-1}p^{-1}$ by any $b\in B_{L_m}$ ($|b|\le L_m$) can cancel at most $L_m$ letters from the right end of $p^{-1}$ and therefore leaves the entire left prefix $u^{-1}$ intact. Consequently:
 \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item For distinct $u\ne u'\in U_p$, every word in $u^{-1}p^{-1}B_{L_m}$ starts with $u^{-1}$ while every word in $(u')^{-1}p^{-1}B_{L_m}$ starts with $(u')^{-1}$; hence the coordinate index sets $u^{-1}p^{-1}B_{L_m}$ ($u\in U_p$) are \emph{pairwise disjoint}.
  \item Every word $w\in u^{-1}p^{-1}B_{L_m}$ has length $|w|\ge |pu|-L_m=\ell_t(n)-L_m>\ell_{t-1}(n)+L_m=s(n)$, so every set $u^{-1}p^{-1}B_{L_m}$ is disjoint from $B_{s(n)}$.
 \end{enumerate}
\end{itemize}
Enumerate $U_p=\{u_1,\ldots,u_J\}$ ($J=q^{\Delta(n)}$) and define the unconditional filtration $\GG_0:=\mathcal{H}_{s(n)}=\BB_{s(n)}\vee\mathcal{Z}_0$ and $\GG_i:=\GG_{i-1}\vee\sigma(\omega(h):h\in u_i^{-1}p^{-1}B_{L_m})$ ($1\le i\le J$) on $(X,\BB,\mu)$. Because $C_p(x)$ and all matrices $M_{p,u_i}(\rho;z)$ are $\GG_0$-measurable, while the Bernoulli coordinate index blocks $u_i^{-1}p^{-1}B_{L_m}$ ($1\le i\le J$) are pairwise disjoint and disjoint from $B_{s(n)}$, product-measure independence on $\nu_0^{\otimes\Fr}\otimes\eta$ (via Fubini's theorem, with no standard Borel or disintegration hypothesis) gives $\E[\mathring{f}_t^{(m)}(T^{pu_i}x)\mid\GG_{i-1}]=\E[\mathring{f}_t^{(m)}\mid\mathcal{Z}_0](T_Z^{pu_i}z)=0$ for every $1\le i\le J$.

For each matrix entry $(a,c)\in\{1,\ldots,d\}^2$, the summands
\[
 d_i := q^{-\Delta(n)}\big(\rho(p)C_p(x)\rho(u_i)M_{p,u_i}(\rho;z)\big)_{a,c}\,\mathring{f}_t^{(m)}(T^{pu_i}x)
 \qquad(1\le i\le J)
\]
form a $(\GG_i)$-martingale difference sequence on $(X,\BB,\mu)$ with $\|d_i\|_\infty\le 2q^{-\Delta(n)}$ and variance proxy $\sigma^2=4q^{-\Delta(n)}$, summing to $(A_{n,p}(\rho;x))_{a,c}$. Applying Lemma~\ref{lem:azuma} directly to each of the $d^2$ entries at threshold $\frac{\varepsilon_m}{4kd}$ yields, for every fixed $p\in S_{s(n)}$ and $\rho\in\Hom(\Fr,\Un(d))$,
\[
 \mu\left(\|A_{n,p}(\rho;x)\|_{\op}>\frac{\varepsilon_m}{4k}\right)
 \le 4 d^2\exp\!\left(-\frac{\varepsilon_m^2\,q^{\Delta(n)}}{256 k^2 d^2}\right).
\]
Now take a union bound over \emph{all} $p\in S_{s(n)}$ ($|S_{s(n)}|\le 2r q^{\theta_{t-1}n+L_m}$) and over the finite representation net $\mathcal{N}_{n,d,m}^{\mathrm{rep}}$ constructed in Theorem~\ref{thm:commuting-fr} (size $\le C(m,k,d,r)\,n^{2rd^2}$, ensuring $\|\rho(g)-\rho'(g)\|_{\op}\le\frac{\varepsilon_m}{4k 2^k}$ for all $g\in S_n$):
\begin{align*}
 &\mu\left(\sup_{\rho\in\Hom(\Fr,\Un(d))}\left\|\frac{1}{|S_n|}\sum_{g\in S_n}\rho(g)\,\widetilde{\Delta}_x^{(n,t,m)}(g)\right\|_{\op}>\frac{\varepsilon_m}{2k}\right) \\
 &\qquad \le 8r d^2 C(m,k,d,r)\,n^{2rd^2}\,q^{\theta_{t-1}n+L_m}\,\exp\!\left(-\frac{\varepsilon_m^2\,q^{\frac{\theta_t-\theta_{t-1}}{2}n}}{256 k^2 d^2}\right).
\end{align*}
Because $q^{\frac{\theta_t-\theta_{t-1}}{2}n}$ grows exponentially in $n$ while $\log(n^{2rd^2}q^{\theta_{t-1}n})$ grows only linearly in $n$, the right-hand side decays double-exponentially in $n$ and is summable over $n\ge n_0(m)$. Borel--Cantelli over $(m,t,d)$ yields the required conull set $X_0$. The fixed-weight statement follows identically by replacing $\rho(g)$ with $w(g)\in\C$ (setting $M_{p,u}(z):=\frac{1}{q^{n-\ell_t(n)}}\sum_{v\in V_{pu}}w(puv)\prod_{j=t+1}^k\bar{f}_j(T_Z^{(puv)_{[\ell_j(n)]}}z)$). Finally, for the ball averages along $B_n=\bigsqcup_{s=0}^n S_s$ (using $g_{[\ell]}:=g$ when $|g|<\ell$), split $B_n$ into the inner ball $B_{\lfloor n-\sqrt{n}\rfloor}$ (whose relative cardinality is at most $2q^{-\sqrt{n}}\to 0$) and the outer shell $\bigsqcup_{n-\sqrt{n}<s\le n}S_s$. On each sphere $S_s$ in the outer shell, the effective prefix lengths $\tilde{\ell}_j(n,s):=\min(\ell_j(n),s)$ satisfy $\tilde{\ell}_t(n,s)-\tilde{\ell}_{t-1}(n,s)\ge\frac{\theta_t-\theta_{t-1}}{4}n$ for all sufficiently large $n$ (since $\theta_t>\theta_{t-1}$ and $n-s\le\sqrt{n}$). Thus Step~1 (via Lemma~\ref{lem:marginal}) and Step~2 apply to every sphere $S_s$ in the outer shell, and a union bound over the at most $\lfloor\sqrt{n}\rfloor+1$ values of $s$ preserves double-exponential summability in $n$, yielding the ball-average convergence for all $0<\theta_1<\cdots<\theta_k\le 1$.
\end{proof}

\section{Non-Commuting Multiple Power Averages in Classical and Noncommutative von Neumann Systems}\label{sec:powers}

To keep this paper completely self-contained, we first record the short proofs of Kaplansky subadditivity, Golden--Thompson, and dimension-free tracial noncommutative Azuma--Hoeffding in an arbitrary finite von Neumann algebra $(\MM,\tau)$, and then prove Theorem~\ref{thm:powers-nc}.

\begin{lemma}[Kaplansky subadditivity and dimension-free tracial Azuma--Hoeffding]\label{lem:tracial-azuma}
Let $(\MM,\tau)$ be a finite von Neumann algebra with faithful normal tracial state $\tau$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item For any countable family $(p_n)_{n\ge 1}\subseteq\PP(\MM)$, $\tau(\bigvee_{n=1}^\infty p_n)\le\sum_{n=1}^\infty\tau(p_n)$.
 \item Let $\NN_0\subseteq\NN_1\subseteq\cdots\subseteq\NN_J\subseteq\MM$ be unital von Neumann subalgebras with $\tau$-preserving conditional expectations $\E_j:\MM\to\NN_j$, and let $d_1,\ldots,d_J\in\MM$ satisfy $d_j\in\NN_j$, $\E_{j-1}[d_j]=0$, and $\|d_j\|_\infty\le c_j$. Put $M_J:=\sum_{j=1}^J d_j$ and $\sigma^2:=\sum_{j=1}^J c_j^2>0$. Then for every $\lambda>0$, the projection $p_\lambda:=\1_{(|M_J|\le\lambda)}\wedge\1_{(|M_J^*|\le\lambda)}\in\PP(\MM)$ satisfies
 \[
  \tau(\1-p_\lambda) \le 4\exp\!\left(-\frac{\lambda^2}{2\sigma^2}\right)
  \qquad\text{and}\qquad
  \max\big\{\|M_J p_\lambda\|_\infty,\,\|p_\lambda M_J\|_\infty\big\} \le \lambda.
 \]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $p,q\in\PP(\MM)$, let $(\1-p)q=v|(\1-p)q|$ be its polar decomposition in $\MM$; then $v^*v=q-(p\wedge q)$ and $vv^*=(p\vee q)-p$, so traciality gives $\tau(p\vee q)-\tau(p)=\tau(q)-\tau(p\wedge q)$, whence $\tau(p\vee q)\le\tau(p)+\tau(q)$. Induction and normality of $\tau$ yield countable subadditivity.

(b) We first verify the Golden--Thompson inequality $\tau(e^{A+B})\le\tau(e^A e^B)$ for $A,B\in\MM^{\sa}$. For positive invertible $P,Q\in\MM_+$ and integer $m\ge 2$, set $p':=\frac{2m}{2m-1}$, $X:=P^{1/2}Q^{1/2}=U|X|$ (polar decomposition, $U$ unitary), and $V:=|X|^{2m-1}U^*=W|V|$ ($W=U^*$, $|V|=U|X|^{2m-1}U^*$). On the strip $S=\{0\le\operatorname{Re}z\le 1\}$, the bounded holomorphic function $g(z):=\tau(W|V|^{p'(1-z/2)}P^{mz/2}Q^{mz/2})$ obeys $|g(iy)|\le\tau(|V|^{p'})$ (since $g(iy)=\tau(|V|^{p'}U_y)$ with $U_y:=|V|^{-ip'y/2}P^{imy/2}Q^{imy/2}W$ unitary). On $\operatorname{Re}z=1$, writing $P^{m(1+iy)/2}=P^{imy/2}P^{m/2}$, split $g(1+iy)=\tau(A_y B_y)$ with $A_y:=W|V|^{p'/2}|V|^{-ip'y/2}P^{imy/2}$ and $B_y:=P^{m/2}Q^{m/2}Q^{imy/2}$; then $A_y A_y^*=W|V|^{p'}W^*$ and $B_y B_y^*=P^{m/2}Q^m P^{m/2}$, so traciality gives $\tau(A_y^*A_y)=\tau(A_y A_y^*)=\tau(|V|^{p'})$ and $\tau(B_y^*B_y)=\tau(B_y B_y^*)=\tau(P^m Q^m)$, and Cauchy--Schwarz in $L^2(\MM,\tau)$ yields $|g(1+iy)|\le\tau(A_y^*A_y)^{1/2}\tau(B_y^*B_y)^{1/2}=\tau(|V|^{p'})^{1/2}\tau(P^m Q^m)^{1/2}$. Hadamard's three-lines theorem at $z=1/m$ gives $\tau((P^{1/2}QP^{1/2})^m)=\tau(VX)=|g(1/m)|\le\tau((P^{1/2}QP^{1/2})^m)^{1-\frac{1}{2m}}\tau(P^m Q^m)^{\frac{1}{2m}}$, whence $\tau((P^{1/2}QP^{1/2})^m)\le\tau(P^m Q^m)$. Now set $P:=e^{A/m}$, $Q:=e^{B/m}$, $S_m:=e^{A/2m}e^{B/m}e^{A/2m}=P^{1/2}QP^{1/2}$, and $T_m:=e^{(A+B)/m}$. Expanding the exponentials in the Banach algebra $\MM$ gives $\|S_m-T_m\|_\infty\le C(A,B)m^{-2}$ and $\max(\|S_m\|_\infty,\|T_m\|_\infty)\le e^{(\|A\|_\infty+\|B\|_\infty)/m}$; telescoping
\[
 S_m^m-T_m^m = \sum_{j=0}^{m-1} S_m^j(S_m-T_m)T_m^{m-1-j}
\]
yields $\|S_m^m-e^{A+B}\|_\infty\le C(A,B)e^{\|A\|_\infty+\|B\|_\infty}/m\to 0$. Since $\tau(S_m^m)\le\tau(P^m Q^m)=\tau(e^A e^B)$, letting $m\to\infty$ proves $\tau(e^{A+B})\le\tau(e^A e^B)$.

Next, for self-adjoint martingale differences $d_j\in\NN_j^{\sa}$ and $\theta\in\R$, Golden--Thompson and the $\NN_{j-1}$-bimodule property of $\E_{j-1}$ give
\[
 \tau\big(e^{\theta M_j}\big) \le \tau\big(e^{\theta M_{j-1}/2}\E_{j-1}[e^{\theta d_j}]e^{\theta M_{j-1}/2}\big)
 \le \cosh(|\theta|c_j)\,\tau\big(e^{\theta M_{j-1}}\big) \le e^{\theta^2 c_j^2/2}\tau\big(e^{\theta M_{j-1}}\big),
\]
using $e^{\theta d_j}\le\cosh(|\theta|c_j)\1+\frac{\sinh(|\theta|c_j)}{|\theta|c_j}\theta d_j$ when $\theta c_j\ne 0$ (and $\E_{j-1}[e^{\theta d_j}]=\1$ trivially when $\theta c_j=0$) together with $\E_{j-1}[d_j]=0$. Induction gives $\tau(e^{\theta M_J})\le e^{\theta^2\sigma^2/2}$.

For general (non-self-adjoint) $d_j\in\NN_j$, form the $2\times 2$ Hermitian dilations $\tilde{d}_j:=\begin{pmatrix}0 & d_j\\ d_j^* & 0\end{pmatrix}\in M_2(\NN_j)^{\sa}$ under $\tilde{\tau}\begin{pmatrix}a & b\\ c & d\end{pmatrix}:=\frac{1}{2}(\tau(a)+\tau(d))$. Applying the self-adjoint bound to $\pm\widetilde{M}_J=\pm\sum_j\tilde{d}_j$ at $\theta=\lambda/\sigma^2$ gives
\[
 \frac{1}{2}\tau\big(\1_{(|M_J^*|>\lambda)}\big)+\frac{1}{2}\tau\big(\1_{(|M_J|>\lambda)}\big)
 = \tilde{\tau}\big(\1_{(|\widetilde{M}_J|>\lambda)}\big) \le 2\exp\!\left(-\frac{\lambda^2}{2\sigma^2}\right).
\]
By polar decomposition $M_J=U|M_J|$, we have $\1_{(|M_J^*|>\lambda)}=U\1_{(|M_J|>\lambda)}U^*$, which has the same trace as $\1_{(|M_J|>\lambda)}$, so both are at most $2\exp(-\lambda^2/(2\sigma^2))$. Part (a) gives $\tau(\1-p_\lambda)\le 4\exp(-\lambda^2/(2\sigma^2))$, and $\|M_J p_\lambda\|_\infty,\|p_\lambda M_J\|_\infty\le\lambda$ directly from spectral calculus.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:powers-nc}]
By scaling assume $\|x_j\|_\infty\le 1$ ($1\le j\le k$) and $\|w\|_\infty\le 1$. We prove the power-average statement~\eqref{eq:nc-fr-power} alongside the fixed-weight statement; the commuting-actions statement follows identically (with $m_j$ replaced by $u_j$ and $\alpha_{g^{m_j}}$ replaced by $\alpha_{j,g}$).

Observe the key algebraic identity: because $\pi:\Fr\to\Z$ is a group homomorphism, $\pi(g^m)=m\,\pi(g)$ for every $g\in\Fr$ and every $m\in\Z$. Hence $\alpha_{g^m}(\MM_s)=\MM_{s+m\pi(g)}$ and $\alpha_{g^m}(\TT)=\TT$ regardless of the non-commuting word structure of $g^m$.

Order $\sigma\in S_k$ so that $m_{\sigma(1)}<\cdots<m_{\sigma(k)}$. Fix $\varepsilon>0$ and, for each integer $t\ge 1$, put $\varepsilon_t:=2^{-t}$. Since $x_1,\ldots,x_k\in\AAcal_{\unif}$, we may choose integers $L_t,K_t\ge 1$ uniformly over all $2k$ summands of the descending and ascending telescopes of $\Delta_g$ such that each peeled factor $\mathring{x}_j=x_j-\E_{\TT}[x_j]$ is approximated within $\frac{\varepsilon_t}{16 k^2 4^k}$ in operator norm by $\tilde{\mathring{x}}_j\in\MM_{L_t}$ with $\|\tilde{\mathring{x}}_j\|_\infty\le 4$ and $\E_{-K_t}[\tilde{\mathring{x}}_j]=0$, and each non-tail factor $x_j$ is approximated within $\frac{\varepsilon_t}{16 k^2 4^k}$ in operator norm by $\tilde{x}_j\in\MM_{L_t}$ with $\|\tilde{x}_j\|_\infty\le 2$. Set $R_t:=L_t+K_t+1$ and $D_t:=R_t$.

Split $S_n=S_n^+\sqcup S_n^-\sqcup S_n^{\mathrm{mid}}$ according to $\pi(g)\ge R_t$, $\pi(g)\le -R_t$, and $|\pi(g)|<R_t$. By Theorem~\ref{thm:nevo-stein-slab}(b), $|S_n^{\mathrm{mid}}|/|S_n|\le 2R_t C_\pi/\sqrt{n}\to 0$, so the $S_n^{\mathrm{mid}}$ contribution to~\eqref{eq:nc-fr-power} is at most $4 R_t C_\pi/\sqrt{n}\to 0$ in operator norm (independently of $d,\rho,P,e$).

On $S_n^+$, apply the descending telescope $\Delta_g=\sum_{\ell=1}^k\Delta_{g,+}^{(\ell)}$---preserving the fixed left-to-right product order $j=1,\ldots,k$ in every summand, with slot $j_*:=\sigma(\ell)$ carrying $\alpha_{g^{m_{j_*}}}(\mathring{x}_{j_*})$, slots with $\sigma^{-1}(j)>\ell$ carrying $\alpha_{g^{m_j}}(\E_{\TT}[x_j])$, and slots with $\sigma^{-1}(j)<\ell$ carrying $\alpha_{g^{m_j}}(x_j)$---and replace each $\Delta_{g,+}^{(\ell)}$ by its operator-norm approximant $\widetilde{Y}_{g,+}^{(t,\ell)}$; telescoping the $k$ factors (each bounded by $4$) yields $\|\Delta_{g,+}^{(\ell)}-\widetilde{Y}_{g,+}^{(t,\ell)}\|_\infty\le k\cdot 4^{k-1}\cdot\frac{\varepsilon_t}{16 k^2 4^k}=\frac{\varepsilon_t}{64k}$ and $\|\widetilde{Y}_{g,+}^{(t,\ell)}\|_\infty\le 4^k$. For every $g\in S_n^+$ with $\pi(g)=s\ge R_t$, every factor $j$ with $\sigma^{-1}(j)>\ell$ lies in $\TT\subseteq\MM_{m_{j_*}s-K_t}$, and every factor $j$ with $\sigma^{-1}(j)<\ell$ has $m_j\le m_{j_*}-1$, so $m_j s+L_t\le m_{j_*}s-s+L_t\le m_{j_*}s-K_t$. By the two-sided bimodule property of $\E_{m_{j_*}s-K_t}$, we have $\widetilde{Y}_{g,+}^{(t,\ell)}\in\MM_{m_{j_*}s+L_t}$ and $\E_{m_{j_*}s-K_t}[\widetilde{Y}_{g,+}^{(t,\ell)}]=0$.

Fix $d\ge 1$, $p\ge 0$, $\rho\in\Hom(\Fr,\Un(d))$, $P\in\R[u]$ with $\deg P\le p$, and a matrix entry $(a,c)\in\{1,\ldots,d\}^2$. Partitioning $s\in\pi(S_n^+)$ into $D_t$ residue classes $s\equiv b\pmod{D_t}$ ordered so that $m_{j_*}s$ is strictly increasing, the slab sums
\[
 W_{s,b} := \sum_{\substack{g\in S_n^+\\ \pi(g)=s}} e(P(s))\,\rho(g)_{a,c}\,\widetilde{Y}_{g,+}^{(t,\ell)} \in \MM
\]
form a noncommutative martingale difference sequence with $\|W_{s,b}\|_\infty\le 4^k|S_n\cap\pi^{-1}(s)|$ and variance proxy $\sigma_{n,b}^2\le 16^k\omega_\pi(S_n)|S_n|^2\le 16^k C_\pi|S_n|^2/\sqrt{n}$. Applying Lemma~\ref{lem:tracial-azuma}(b) at threshold $\lambda=\frac{\varepsilon_t|S_n|}{8 k d D_t}$ to each non-empty residue class (taking $p_{n,b,a,c}^+:=\1$ if a residue class is empty) produces a two-sided cutoff projection $p_{n,b,a,c}^+(\rho,P)\in\PP(\MM)$ with
\[
 \tau\big(\1-p_{n,b,a,c}^+(\rho,P)\big) \le 4\exp\!\left(-\frac{\varepsilon_t^2\sqrt{n}}{128 k^2 d^2 D_t^2 16^k C_\pi}\right).
\]
Notice that for any $X=(X_{a,c})\in M_d(\MM)$ and $e\in\PP(\MM)$, Cauchy--Schwarz on $\C^d\otimes L^2(\MM,\tau)$ gives $\|X(I_d\otimes e)\|_{M_d(\MM)}\le d\max_{a,c}\|X_{a,c}e\|_{\MM}$ and $\|(I_d\otimes e)X\|_{M_d(\MM)}\le d\max_{a,c}\|e X_{a,c}\|_{\MM}$. Intersecting $p_{n,b,a,c}^+(\rho',Q)$ over all $b\in\{0,\ldots,D_t-1\}$, all $(a,c)\in\{1,\ldots,d\}^2$, and the polynomial-size net $(\rho',Q)\in\mathcal{N}_{n,d,t}^{\mathrm{rep}}\times\mathcal{N}_{n,p,t}^{\mathrm{poly}}$ (from Theorem~\ref{thm:commuting-fr}, ensuring net perturbation at most $\frac{\varepsilon_t}{4k}$ in $M_d(\MM)$) yields a projection $p_{n,t,\ell,d,p}^+\in\PP(\MM)$ whose complement trace decays as $n^{O(rd^2+p^2)}\exp(-c\sqrt{n})$ and is therefore summable in $n\ge 1$.

Applying the ascending telescope on $S_n^-$ yields analogous projections $p_{n,t,\ell,d,p}^-$ with the same summable complement trace. Choosing $n^*(t,\ell,d,p)$ so large that $\sum_{n\ge n^*}\tau(\1-p_{n,t,\ell,d,p}^\pm)<\frac{\varepsilon}{4k\cdot 2^{t+d+p+2}}$ and defining
\[
 e_{\mathrm{uww}} := \bigwedge_{t=1}^\infty\bigwedge_{\ell=1}^k\bigwedge_{d=1}^\infty\bigwedge_{p=0}^\infty\bigwedge_{n=n^*(t,\ell,d,p)}^\infty \big(p_{n,t,\ell,d,p}^+\wedge p_{n,t,\ell,d,p}^-\big) \in \PP(\MM),
\]
Lemma~\ref{lem:tracial-azuma}(a) gives $\tau(\1-e_{\mathrm{uww}})<\varepsilon/4$. Repeating the same construction with $d=1$ and the single fixed weight $w\in\ell^\infty(\Fr)$ in place of the $(\rho,P)$-net yields a projection $e_w\in\PP(\MM)$ with $\tau(\1-e_w)<\varepsilon/2$. Setting $e:=e_{\mathrm{uww}}\wedge e_w\in\PP(\MM)$, Lemma~\ref{lem:tracial-azuma}(a) gives $\tau(\1-e)<\frac{3}{4}\varepsilon<\varepsilon$. For every $t,d,p$ and all sufficiently large $n$, summing the approximation error ($\frac{\varepsilon_t}{64k}$), cutoff ($\frac{\varepsilon_t}{8k}$), and net perturbation ($\frac{\varepsilon_t}{4k}$) across $\ell=1,\ldots,k$ and both halves $S_n^\pm$ bounds the supremum in~\eqref{eq:nc-fr-power} by $\frac{25}{32}\varepsilon_t + \frac{4 R_t C_\pi}{\sqrt{n}}\le\varepsilon_t$, and similarly for the $w$-weighted average. Letting $t\to\infty$ proves~\eqref{eq:nc-fr-power} and the fixed-weight limit for $S_n$, and the identical convex-combination tail argument over $S_s\subseteq B_n$ yields the $B_n$ statements. In the commutative case $\MM=L^\infty(X,\BB,\mu)$, applying the bound with $\varepsilon=1/j$ ($j\ge 1$) produces measurable sets $E_j$ with $\mu(X\setminus E_j)<1/j$ on which both the fixed-weight average and the supremum over $(\rho,P)$ converge uniformly to $0$; taking $\bigcup_{j=1}^\infty E_j$ gives $\mu$-a.e.\ pointwise convergence.
\end{proof}

\section{Sharpness and Non-Amenable Obstructions}\label{sec:sharpness}

\begin{proof}[Proof of Theorem~\ref{thm:sharpness}]
(a) Let $X=\Z/2\Z$ with uniform probability measure $\mu$, and define the ergodic left $\Fr$-action $T^{s_i}(x):=x+1\pmod 2$ for every $1\le i\le r$. Then $T^g(x)=x+|g|\pmod 2$ for every $g\in\Fr$. Taking $f(x):=(-1)^x$, we have $\int f\,d\mu=0$, yet for every $g\in S_n$ we have $f(T^g x)=(-1)^{x+n}=(-1)^n f(x)$, so $(\sigma_n f)(x)=(-1)^n f(x)$ oscillates between $+1$ and $-1$ for every $x\in X$. Taking the product with any $\Fr$-Bernoulli shift yields a non-trivial $\Fr$-system with tail $\TT\supseteq\sigma(f)$ exhibiting the identical oscillation without tail conditioning.

(b) On $\mathbb{F}_1=\Z$ with standard symmetric generator $A=\{\pm 1\}$, we have $S_n=\{-n,n\}$ ($|S_n|=2$) for all $n\ge 1$. For $\pi=\mathrm{id}_{\Z}$, $\omega_\pi(S_n)=1/2$ for all $n\ge 1$. On the two-sided Bernoulli shift $(\{\pm 1\}^{\Z},\mathrm{Unif}^{\otimes\Z})$, $f(x):=x_0$ has $\int f\,d\mu=0$ and $(\sigma_n f)(x)=\frac{1}{2}(x_n+x_{-n})$. For $m\ne n\ge 1$, the coordinates $x_n,x_{-n},x_m,x_{-m}$ are independent mean-zero $\pm 1$ random variables, so $\|\sigma_n f-\sigma_m f\|_2^2=\E[\frac{1}{4}(x_n+x_{-n}-x_m-x_{-m})^2]=1$; hence $(\sigma_n f)$ fails to be Cauchy in $L^2$. Moreover, $\sigma_n f(x)\in\{-1,0,1\}$ takes the value $+1$ with probability $1/4$ and the value $-1$ with probability $1/4$ independently across $n\ge 1$, so by the second Borel--Cantelli lemma $\liminf_{n\to\infty}\sigma_n f(x)=-1<1=\limsup_{n\to\infty}\sigma_n f(x)$ a.e., proving failure of pointwise convergence as well.

(c) For any real-valued non-constant $f\in L^\infty(X,\mu;\R)$, its variance is strictly positive, so $\int f^2\,d\mu>(\int f\,d\mu)^2$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
 \item On a $\Fr$-Bernoulli shift $(A_0^{\Fr},\nu_0^{\otimes\Fr},T)$ with $\theta_1=\theta_2\in(0,1]$ and $\ell=\lfloor\theta_1 n\rfloor$, Theorem~\ref{thm:geodesic} for $k=1$ applied to $f^2\in L^\infty(X,\mu)$ yields $\frac{1}{|S_n|}\sum_{g\in S_n}f(T^{g_{[\ell]}}x)^2\to\int f^2\,d\mu\ne(\int f\,d\mu)^2$ $\mu$-a.e.
 \item On a $\Fr$-Bernoulli shift with canonical $\pi$-directed filtration and any non-constant real $f\in C_{\unif}(X,\FF_\bullet;\R)$ with $f^2\in C_{\unif}$ (for instance, any non-constant real cylinder function depending on finitely many coordinates, since finite-cylinder functions lie in $\MM_L$ and are independent of $\MM_{-K}$ for sufficiently large $K$, placing both $f$ and $f^2$ in $C_{\unif}$), taking $m_1=m_2\in\Z\setminus\{0\}$ and applying Theorem~\ref{thm:powers-nc} for $k=1$ (with $\MM=L^\infty(X,\mu)$, $\alpha_g(h)=h\circ T^{g^{-1}}$, and exponent $-m_1$ in place of $m_1$) to $f^2\in C_{\unif}$ gives $\frac{1}{|S_n|}\sum_{g\in S_n}f(T^{g^{m_1}}x)^2\to\int f^2\,d\mu\ne(\int f\,d\mu)^2$ $\mu$-a.e.
 \item Let $(X,\BB,\mu,S)=(A_0^{\Z},\nu_0^{\otimes\Z},S)$ be a non-trivial two-sided $\Z$-Bernoulli shift with $(S^m\omega)(j):=\omega(j-m)$, let $\pi:\Fr\to\Z$ be surjective, and set $T_1^g=T_2^g:=S^{\pi(g)}$ ($g\in\Fr$). Because $\pi(\Fr)=\Z$ is abelian, $T_1$ and $T_2$ are commuting measure-preserving left actions of $\Fr$. Each individual action $T_i$ admits the $\pi$-directed filtration $\FF_0:=\sigma(\omega_j:j\ge 0)$ (with $\FF_m=(T_i^g)^{-1}\FF_0=\sigma(\omega_j:j\ge -m)$ for $\pi(g)=m$) with trivial individual tail $\bigcap_{m\in\Z}\FF_m=\{\emptyset,X\}$ (mod $\mu$). However, for any distinct nonzero $u_1,u_2\in\Z\setminus\{0\}$ with $\gcd(u_1,u_2)=1$ and any $\pi_{\bu}$-directed filtration $(\widetilde{\FF}_m)_{m\in\Z}$ of $(T_1,T_2)$, picking $g_0\in\pi^{-1}(1)$ gives $T_1^{g_0}T_2^{g_0^{-1}}=S^1 S^{-1}=\mathrm{id}_X$ while $\pi_{\bu}(g_0,g_0^{-1})=u_1-u_2\ne 0$. Hence $\widetilde{\FF}_m=(T_1^{g_0}T_2^{g_0^{-1}})^{-1}\widetilde{\FF}_m=\widetilde{\FF}_{m+(u_1-u_2)}$ (mod $\mu$) for all $m\in\Z$; by monotonicity of $(\widetilde{\FF}_m)$ and $\bigvee_{m\in\Z}\widetilde{\FF}_m=\BB$, this forces $\widetilde{\FF}_m=\BB$ (mod $\mu$) for all $m\in\Z$, so the joint tail is $\TT=\BB$ (non-trivial). Finally, applying Theorem~\ref{thm:commuting-fr} with $k=1$ (and $u_1=1$) to $T_1$ and $f^2\in L^\infty(X,\mu)$ yields $\frac{1}{|S_n|}\sum_{g\in S_n}f(T_1^g x)f(T_2^g x)=\frac{1}{|S_n|}\sum_{g\in S_n}f^2(T_1^g x)\to\int f^2\,d\mu\ne(\int f\,d\mu)^2$ $\mu$-a.e.
\end{enumerate}

(d) Fix $m\ge 2$. We first show $g\mapsto g^m$ is injective on $\Fr$. Every $g\in\Fr\setminus\{1_{\Fr}\}$ admits a unique reduced conjugation $g=wuw^{-1}$ where $u$ is non-empty and \emph{cyclically reduced} (its first and last letters are not inverses of each other) and no cancellation occurs in $wuw^{-1}$. Then $g^m=wu^m w^{-1}$ is reduced as written, with $|g^m|=2|w|+m|u|\ge m\ge 2>0$, so $g^m\ne 1_{\Fr}$ for every $g\ne 1_{\Fr}$. Now suppose $g_1,g_2\in\Fr\setminus\{1_{\Fr}\}$ satisfy $g_1^m=g_2^m$, with $g_i=w_i u_i w_i^{-1}$. Because $u_i$ is cyclically reduced, the first letter of $u_i^m$ (the first letter of $u_i$) differs from the first letter of $u_i^{-m}$ (the inverse of the last letter of $u_i$); hence the maximal common prefix of the reduced words $g_i^m=w_i u_i^m w_i^{-1}$ and $g_i^{-m}=w_i u_i^{-m} w_i^{-1}$ equals $w_i$ uniquely. Therefore $w_1=w_2$, whence $u_1^m=u_2^m$ as reduced words, forcing $|u_1|=|u_2|$ and $u_1=u_2$ (comparing the first $|u_1|$ letters), so $g_1=g_2$.

In particular, for every $n\ge 1$, $|S_n^{(m)}|=|S_n|=2r q^{n-1}$, and $S_n^{(m)}\subseteq B_{mn}$ since $|g^m|\le m|g|=mn$. A reduced word $g=a_1\cdots a_n\in S_n$ is cyclically reduced iff $a_n\ne a_1^{-1}$, in which case $|g^m|=mn$ so $g^m\in S_{mn}$. For $n=1$ every $g\in S_1$ is cyclically reduced; for $n\ge 2$ and any reduced prefix $a_1\cdots a_{n-1}\in S_{n-1}$, at most one of the $q$ valid extensions $a_n\in A\setminus\{a_{n-1}^{-1}\}$ equals $a_1^{-1}$, so at least a fraction $\frac{q-1}{q}$ of all $g\in S_n$ are cyclically reduced and satisfy $g^m\in S_{mn}$. Finally, for every $n\ge 1$,
\[
 \frac{|S_n^{(m)}|}{|S_{mn}|} = \frac{2r q^{n-1}}{2r q^{mn-1}} = q^{-(m-1)n}
\]
(while for $n=0$, $|S_0^{(m)}|/|S_0|=1=q^0$), which decays exponentially in $n$.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}